\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.87]{helvet}
\usepackage[margin=27mm,top=27mm,bottom=26mm,headheight=23pt,headsep=12pt,footskip=32pt]{geometry}
\usepackage{microtype,booktabs,array,enumitem,needspace,fancyhdr,titlesec}
\usepackage{tikz}
\usepackage[font=small,labelfont={sf,bf},labelsep=period]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\input{glyphtounicode}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{floorleftbig}{230A}
\pdfglyphtounicode{floorleftBig}{230A}
\pdfglyphtounicode{floorleftbigg}{230A}
\pdfglyphtounicode{floorleftBigg}{230A}
\pdfglyphtounicode{floorrightbig}{230B}
\pdfglyphtounicode{floorrightBig}{230B}
\pdfglyphtounicode{floorrightbigg}{230B}
\pdfglyphtounicode{floorrightBigg}{230B}
\pdfglyphtounicode{ceilingleftbig}{2308}
\pdfglyphtounicode{ceilingleftBig}{2308}
\pdfglyphtounicode{ceilingleftbigg}{2308}
\pdfglyphtounicode{ceilingleftBigg}{2308}
\pdfglyphtounicode{ceilingrightbig}{2309}
\pdfglyphtounicode{ceilingrightBig}{2309}
\pdfglyphtounicode{ceilingrightbigg}{2309}
\pdfglyphtounicode{ceilingrightBigg}{2309}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{angbracketleftbig}{27E8}
\pdfglyphtounicode{angbracketleftBig}{27E8}
\pdfglyphtounicode{angbracketleftbigg}{27E8}
\pdfglyphtounicode{angbracketleftBigg}{27E8}
\pdfglyphtounicode{angbracketrightbig}{27E9}
\pdfglyphtounicode{angbracketrightBig}{27E9}
\pdfglyphtounicode{angbracketrightbigg}{27E9}
\pdfglyphtounicode{angbracketrightBigg}{27E9}
\pdfglyphtounicode{radicalbig}{221A}
\pdfglyphtounicode{radicalBig}{221A}
\pdfglyphtounicode{radicalbigg}{221A}
\pdfglyphtounicode{radicalBigg}{221A}
\pdfglyphtounicode{slashbig}{002F}
\pdfglyphtounicode{slashBig}{002F}
\pdfglyphtounicode{slashbigg}{002F}
\pdfglyphtounicode{slashBigg}{002F}
\pdfglyphtounicode{backslashbig}{005C}
\pdfglyphtounicode{backslashBig}{005C}
\pdfglyphtounicode{backslashbigg}{005C}
\pdfglyphtounicode{backslashBigg}{005C}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{vextenddouble}{2016}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceex}{23AA}
\pdfglyphtounicode{bracerighttp}{23AB}
\pdfglyphtounicode{bracerightmid}{23AC}
\pdfglyphtounicode{bracerightbt}{23AD}
\pdfglyphtounicode{hatwide}{005E}
\pdfglyphtounicode{hatwider}{005E}
\pdfglyphtounicode{hatwidest}{005E}
\pdfglyphtounicode{tildewide}{007E}
\pdfglyphtounicode{tildewider}{007E}
\pdfglyphtounicode{tildewidest}{007E}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{integraldisplay}{222B}
\pdfglyphtounicode{integraltext}{222B}
\pdfglyphtounicode{uniondisplay}{222A}
\pdfglyphtounicode{uniontext}{222A}
\pdfglyphtounicode{intersectiondisplay}{2229}
\pdfglyphtounicode{intersectiontext}{2229}
\pdfglyphtounicode{contintegraldisplay}{222E}
\pdfglyphtounicode{contintegraltext}{222E}
\pdftrailerid{}
\DisableLigatures{encoding=*,family=phv}
\definecolor{ink}{HTML}{132D3F}
\definecolor{lake}{HTML}{00635F}
\definecolor{amber}{HTML}{B45C19}
\definecolor{mist}{HTML}{E1ECEA}
\definecolor{slate}{HTML}{465D6A}
\hypersetup{pdftitle={Sharp Disagreement Bounds for Gaussian Probability Flows with Moment-Matched Finite Priors},
  pdfauthor={Rui Hao},pdfsubject={Sharp disagreement bounds for finite Gaussian probability flows.},
  colorlinks=true,linkcolor=lake,citecolor=lake,urlcolor=lake,bookmarksnumbered=true,pdfdisplaydoctitle=true}
\setlist{leftmargin=1.7em,topsep=4pt,itemsep=2pt,parsep=1pt}
\renewcommand{\arraystretch}{1.14}
\allowdisplaybreaks[1]
\renewcommand{\headrulewidth}{.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{mist}\leaders\hrule height\headrulewidth\hfill}}
\fancypagestyle{first}{\fancyhf{}\renewcommand{\headrulewidth}{0pt}\fancyfoot[R]{\sffamily\bfseries\color{ink}\thepage}}
\titleformat{\section}{\Large\bfseries\color{ink}}{\color{lake}\thesection}{.58em}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{\thesubsection}{.55em}{}
\titlespacing*{\section}{0pt}{2.0ex plus .6ex minus .2ex}{.85ex}
\titlespacing*{\subsection}{0pt}{1.8ex plus .5ex minus .2ex}{.5ex}
\newtheoremstyle{claim}{6pt plus 2pt minus 1pt}{5pt plus 1pt minus 1pt}{\normalfont}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{claim}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\Dscr}{\mathcal D}
\newcommand{\Fscr}{\mathcal F}
\newcommand{\Pset}{\mathcal P}
\newcommand{\Ag}{\mathcal E}

\newcommand{\eps}{\varepsilon}

\newcommand{\He}{\mathrm{He}}

\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ind}[1]{\mathbf{1}_{\{#1\}}}

\newcommand{\head}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\sourceurl}[2]{\href{#1}{#2}}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\erf}{erf}
\DeclareMathOperator{\erfc}{erfc}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\sech}{sech}
\newcommand{\rights}{No permission is granted to use this manuscript or supplementary materials for training or fine-tuning AI models without the rights holder’s express written consent.}
\newcommand{\TitleText}{Sharp Disagreement Bounds for Gaussian Probability Flows with Moment-Matched Finite Priors}
\begin{document}
\thispagestyle{first}
\pdfbookmark[0]{\TitleText}{start}
{\noindent\sffamily\small\bfseries\color{lake}27 December 2026\par}
\vspace{5pt}
{\color{lake}\hrule height .85pt}
\vspace{15pt}
{\raggedright\fontsize{22}{26}\selectfont\bfseries\color{ink}
Sharp Disagreement Bounds for Gaussian\\
Probability Flows with Moment-Matched\\
Finite Priors\par}
\vspace{8pt}
\noindent{\large\bfseries Rui Hao}\par
\vspace{10pt}
\noindent\textbf{\color{lake}Abstract.}\enspace
Two exact probability flows can return opposite labels from the same Gaussian observation even when their priors match class moments and induce the same Bayes decision.
We study a finite mirror model with $k$ active axes and signal $t$. For any prescribed squared signal $z$ in a fixed window, the correlation between the terminal label and the source label must have the form $\eta t^k(t^2-z)V(t^2)$, where $\eta=(2^b-1)^{-1/3}$ at bit depth $b$. The same support must allow both orientations $\sigma=\pm1$, with $\sigma V\ge\nu>0$ throughout the window. We fix the margin $\nu$ and the family before taking the bit-depth limit. For moment order $M$ the minimum radius count is $K=M+3$. At this count, as $\nu\downarrow0$, the smallest worst-case agreement has order
\[
 1\quad(M=1),\qquad \nu\quad(M=2),\qquad
 \frac{\nu}{\sqrt{\log\log(e^e/\nu)}}\quad(M\ge3).
\]
The lower bounds hold for any fixed feasible scale bounds. The constructions use sufficiently wide bounds fixed independently of $\nu$. A pairing argument controls the motion of rank cuts. At five radii, the common second moment and a positive-signal estimate limit the gain from the Gaussian tail. We also give bounds for several nodes. In two certified integer examples, disagreement exceeds $96\%$ over the whole window while source accuracy at a specified signal is close to one half.

\smallskip
\noindent{\small\textbf{Keywords.} Gaussian channel, probability flow, moment matching, monotone transport.}
\medskip
\section{Introduction}\label{sec:intro}
A deterministic transport can reproduce a prior exactly and still give little information about the particular source that generated its input. The distinction already appears with finitely many atoms. A noisy observation locates a quantile of its marginal law. An order-preserving flow carries that quantile to a terminal atom. The conditional law of the original atom at the same observation usually spreads its mass over several atoms.

We compare two such transports on one realized observation. Each transport uses its own prior to invert the observation and to continue the flow. The priors have common class-conditional moments, common labels at every support point and a common Bayes decision for every signal in the prescribed window $0<t\le T$. Only the masses change.
\vfill
\noindent{\color{mist}\rule{\linewidth}{.6pt}}\par
\noindent\begin{minipage}{\linewidth}\footnotesize\sffamily\color{slate}
ChatGPT/Codex assisted with the mathematics, software, checks and writing. The internal AI checks do not constitute human peer review.\par\smallskip
\rights
\end{minipage}
\newpage

A prescribed zero of the source correlation makes the comparison quantitative. At a simple interior zero the correlation changes sign, and the two priors must give opposite orientations through that zero. We impose a common lower bound on the signed quotient after removing the zero and the known signal scale. A separate condition keeps the Bayes advantage and the second moment of the posterior on fixed scales. These conditions prevent an arbitrary loss of signal when the priors change.

Our main result identifies three orders of worst-case agreement along the sequence of minimum support sizes. The change from five to six radii occurs while the moment order increases from two to three. The proof uses both changes. It gives no general rule for adding a radius at fixed moment order. The estimates compare orders up to positive multiplicative constants and leave the leading constants undetermined.

The proof locates the possible gain in the far Gaussian tail. At the minimum count for one node, all admissible weights in a batch lie on a line. If the two label rules agree only rarely, pairing their ordered changes of sign bounds the motion of each cut by the product of the agreement probability and the distance between corresponding cuts, up to a factor depending only on $K$. This makes it difficult for both rules to exploit the same tail. A five-radius configuration that could evade the linear bound would also have to satisfy a common second moment. Evaluating the true ranks at a fixed positive signal rules out that configuration.

\subsection{Relation to previous work}
Probability-flow ODEs give deterministic paths with prescribed time marginals \cite{song}. Flow matching obtains a marginal velocity by averaging conditional velocities \cite[Theorem~1]{lipman}. Stochastic interpolants give a broader transport formulation \cite{albergo}. The conditional mean used here fits both descriptions. Its Jacobian is a Gaussian conditional covariance identity \cite{dytso}. Wan et al.\ \cite[Theorem~5.3]{wan} establish convergence at the terminal time under geometric assumptions that include finite support. We give a direct proof for the present parameterization. The scalar endpoint is the monotone rearrangement \cite[Chapter~2]{santambrogio}.

The difference between fidelity to a source and fidelity to its distribution also arises in image restoration \cite{blau}. Garc\'ia Trillos and Sen \cite{garcia} study a denoiser constrained by the latent law through optimal transport. In our scalar Gaussian channel the posterior mean is strictly increasing in the observation. Thus a monotone rearrangement of that mean to the prior also orders observations by their marginal ranks. We measure binary label correlation and disagreement between two fixed endpoint rules. The observation laws under the two priors enter the criterion separately.

Moment comparison and polynomial interpolation have a substantial role in finite Gaussian mixture estimation \cite{wu}. Our constraints match moments within each label class across priors. The construction uses sign functions orthogonal to a finite system, as in the Hobby--Rice theorem \cite{hobby,pinkus}. We also need ordered radii and nonzero derivatives of a common moment on two different branches. The proof below establishes those conditions. We use confluent divided differences to handle repetitions \cite{deboor}. These ingredients delimit the claim of the paper. We make no priority claim for the underlying transport, orthogonality or interpolation methods.

\head{Organization}
Sections~\ref{sec:model}--\ref{sec:rank} state the results and derive the rank formula. Sections~\ref{sec:lower}--\ref{sec:construct} prove the one-node bounds. Sections~\ref{sec:multi}--\ref{sec:finite} treat several nodes and the finite examples. The appendices give auxiliary constructions, proofs and arithmetic certificates.

\newpage
\section{Model and results}\label{sec:model}
\subsection{Finite mirror priors}
Fix integers $M,k\ge1$, an integer $n\ge0$ and a signal window $0<t\le T<\infty$. At bit depth $b$, set
\[
 D=2^b-1,\qquad \eta=D^{-1/3}.
\]
For each batch choose $0<R_1<\cdots<R_K$, signs $s_i\in\{-1,1\}$ and amplitudes $r_2,\ldots,r_k>0$. Let $\epsilon_1,\ldots,\epsilon_k$ be independent fair signs and let $I$ have probabilities $p_i$, independently of these signs. Write
\[
 W=\epsilon_1R_I,\qquad L_1=\epsilon_1s_I,\qquad
 X=b_0+U(W,r_2\epsilon_2,\ldots,r_k\epsilon_k)^\top,\qquad
 L=L_1\prod_{j=2}^k\epsilon_j .
\]
Here $U^\top U=I_k$ and $U^\top b_0=0$. Empty products equal one. In the integer formulation the entries of $X$ are in $\{0,1/D,\ldots,1\}$. A pixel with intensity at least $1/2$ contributes its closed unit square to the foreground. Each foreground is connected. One bounded component of its complement gives $\ell(X)=+1$ and none gives $\ell(X)=-1$. We require $\ell(X)=L$. Appendix~\ref{app:integer} realizes these conditions with $2^k K$ images, fixed dimensions within a family and threshold margin at least $1/(2D)$. The lower bounds use only the mirror coordinates.

The signs, radii, amplitudes, embedding, labels and moment values stay fixed throughout one batch. All admissible weight vectors satisfy
\begin{equation}\label{eq:mass}
 p_i>0,\qquad \sum_i p_i=1,\qquad \sum_i p_i s_i=0,\qquad
 \sum_i p_i(s_i R_i)^j=m_j\quad(1\le j\le M),\qquad m_1>0.
\end{equation}
The scalar moment conditions concern $W$ given $L_1=+1$. The negative class gives their reflections. Balance, the third condition, is separate. In the full model the two classes have probability $1/2$ each. For any monomial $f$ in the coordinates,
\[
 \E_p[f(X)\mid L=\pm1]=\E_p f(X)\ \pm\ \E_p[Lf(X)].
\]
For total degree at most $M$, the first term uses only even powers on each centered axis. The second uses an odd power on every axis. Hence \eqref{eq:mass} matches these conditional moments across priors within each class. The first nonzero labeled moment has degree $k$, since
$\E_p[LW\prod_{j=2}^k r_j\epsilon_j]=m_1\prod_{j=2}^k r_j$.
When $k>1$, the scalar constraints in \eqref{eq:mass} remain part of the model even when matching image moments through degree $M$ does not imply all of them.

\subsection{The observation, endpoint and advantages}
For independent standard Gaussian $G$ of the ambient dimension set $Z_t=tX+G$. Each prior $p$ determines its own flow and terminal rule
\begin{align}
 \partial_t\Psi_{p,t}(g)&=\E_p[X\mid Z_t=\Psi_{p,t}(g)],
       &\Psi_{p,0}(g)&=g,\label{eq:flow}\\
 J_{p,t}(z)&=\ell\left(\lim_{a\to\infty}
       \frac{\Psi_{p,a}(\Psi_{p,t}^{-1}(z))}{a}\right).
       \label{eq:terminal}
\end{align}
The limit exists almost surely under either observation law in a comparison, as proved in Section~\ref{sec:rank}. Each inversion uses the observed $z$. Its recovered initial point need not be the noise $G$ in the data-generating pair.

Let $Y=U^\top Z_t$ and $B(Y)=\prod_{j=1}^k\sgn(Y_j)$. Write $U_p(z)=\E_p[L\mid Z_t=z]$ for the posterior label mean. In addition to \eqref{eq:mass} we require
\begin{equation}\label{eq:bayes}
 \sgn U_p(z)=B(U^\top z)
 \quad\text{for all $0<t\le T$ and all $z$ off the coordinate tie hyperplanes.}
\end{equation}
Define, always under the displayed rule's own prior,
\begin{equation}\label{eq:adv}
 A_p(t)=\E_p[LJ_{p,t}(Z_t)],\qquad
 A_{\star,p}(t)=\E_p\abs{U_p(Z_t)},\qquad
 A_{\mathrm S,p}(t)=\E_p[U_p(Z_t)^2].
\end{equation}
These are the source correlations of the terminal label, the Bayes decision and an independent posterior draw, respectively. The first rule has source accuracy $(1+A_p)/2$. Its unweighted mismatch with its own Bayes rule will be exactly $1/2$.

\subsection{Prescribed nodes and the order of optimization}
Below, $x$ denotes the squared signal and $z$ denotes a prescribed node when $n=1$. Let $\Pset_n$ consist of the monic polynomials $P(x)=\prod_{i=1}^n(x-x_i)$ with $x_i\in[0,T^2]$, including repeated nodes, and put $\Pset_0=\{1\}$. A family provides a batch for every sufficiently large integer $b$. For each $P$ and each orientation $\sigma\in\{+1,-1\}$ the batch selects $p=p_\sigma(P)$, real analytic in the coefficients on a neighborhood of $\Pset_n$. This one choice works over the whole signal window. The minimum weight over that compact parameter set is positive in each batch and may decrease with $b$.

Given fixed bounds $0<c_0<C_0$ and $0<\nu\le1$, impose
\begin{align}
 A_p(t)&=\eta t^kP(t^2)V_p(t^2),&
 \nu&\le \sigma V_p(x)\le C_0 \quad(0\le x\le T^2),\label{eq:factor}\\
 c_0&\le\frac{A_{\star,p}(t)}{\eta t^k}\le C_0,&
 c_0&\le\frac{A_{\mathrm S,p}(t)}{\eta^2 t^{2k}}\le C_0. \label{eq:scales}
\end{align}
The function $V_p$ is analytic on a neighborhood of the closed interval. All normalized quantities at zero mean their continuous limits. These bounds are uniform in the batch, target, orientation and signal. We call a family \emph{admissible} if it satisfies all the preceding requirements. For existence results without prescribed bounds we allow the three positive constants $c_0,C_0,\nu$ to depend on the family.

The lower bound controls the quotient in \eqref{eq:factor}. In particular,
\[
 \abs{A_p(t)}\ge\nu\eta t^k\abs{P(t^2)},\qquad
 \frac{\abs{A_p(t)}}{A_{\star,p}(t)}
 \ge \frac{\nu}{C_0}\abs{P(t^2)}.
\]
At every prescribed positive root the correlation is exactly zero. Odd interior multiplicity gives a sign change and even multiplicity gives a tangency. A root of multiplicity $j$ at zero gives order $k+2j$ in $t$. At $T^2$ we specify the order of vanishing from inside the window.

For $p=p_+(P)$ and $q=p_-(P)$, generate one $Z_t$ under $\pi=p$ or $\pi=q$. Both rules receive that same observation. Define
\begin{align}
 \Dscr_\pi(p,q;t)&=\Prob_{\pi}\{J_{p,t}(Z_t)\ne J_{q,t}(Z_t)\},\label{eq:d}\\
 d_b(\Fscr)&=\inf_{P\in\Pset_n,\ 0<t\le T}\ 
       \min_{\pi\in\{p,q\}}\Dscr_\pi(p,q;t),&
 \delta_b(\Fscr)&=1-d_b(\Fscr).\label{eq:db}
\end{align}
Thus $\delta_b$ is the supremum of the agreement probabilities over targets, positive signals in the window and the two observation laws in a batch. The minimum number of radii is
\begin{equation}\label{eq:kmin}
 K_{\min}(M,n)=
 \begin{cases}M+3,&n=0,\\M+n+2,&n\ge1.\end{cases}
\end{equation}
At this count and for fixed $M,n,k,T,c_0,C_0$, write
\begin{equation}\label{eq:E}
 \Ag_{M,n}(\nu)=\inf_{\Fscr}\limsup_{b\to\infty}\delta_b(\Fscr)
       =1-\sup_{\Fscr}\liminf_{b\to\infty}d_b(\Fscr),
\end{equation}
where the family class is assumed nonempty. We fix $\nu$ and the family before sending $b$ to infinity. Only afterwards do we compare values as $\nu\downarrow0$. A construction may require a starting bit depth that depends on $\nu$.

\subsection{Statements}
Implicit constants are independent of $\nu$ and $b$ unless explicitly qualified. They may depend on $M,n,k,T$ and the fixed scale bounds. We write $f\asymp g$ for $c g\le f\le C g$ with such constants.

\begin{theorem}[Minimum number of radii]\label{thm:min}
For every fixed $M,n,k,T$, the least $K$ admitting a family for some positive scale bounds is \eqref{eq:kmin}. This is a count of distinct positive radii in the mirror model with the scalar moments and balance in \eqref{eq:mass}.
\end{theorem}

\begin{theorem}[Fixed families and varying families]\label{thm:gap}
At $K=K_{\min}$, any fixed admissible family with $n\ge1$ has
$\limsup_b d_b(\Fscr)<1$. In fact, any fixed configuration of distinct interior nodes has a positive agreement gap at every positive signal under each observation law, uniformly in all sufficiently large batches. The gap is uniform on compact sets of such configurations.
For $M\ge2$ and $n\ge1$, there exist sufficiently wide scale bounds $c_0,C_0$ independent of the family. For these bounds and any fixed relaxation, allowing the positive quotient margin $\nu$ to vary with the family gives
$\sup_{\Fscr}
\liminf_b
d_b(\Fscr)=1$.
If $n=0$, one family already gives $1-d_b=O(\eta)$.
\end{theorem}

\begin{theorem}[One prescribed node]\label{thm:main}
Let $n=1$, $K=M+3$ and $H(v)=\sqrt{\log\log(e^e/v)}$ for $0<v\le1$. Set
\begin{equation}\label{eq:main}
 f_M(\nu)=
 \begin{cases}
  1,&M=1,\\
  \nu,&M=2,\\
  \nu/H(\nu),&M\ge3 .
 \end{cases}
\end{equation}
For any fixed feasible bounds $c_0,C_0$, every admissible family satisfies
$\liminf_b\delta_b\ge c f_M(\nu)$.
There are sufficiently wide fixed bounds, independent of $\nu$, for which each sufficiently small $\nu>0$ admits a family with
$\limsup_b\delta_b\le C f_M(\nu)$.
Consequently $\Ag_{M,1}(\nu)\asymp f_M(\nu)$ for those bounds and any fixed relaxation of them.
\end{theorem}

\begin{theorem}[Several prescribed nodes]\label{thm:multi}
Let $n\ge2$, $K=M+n+2$, $l=\lfloor(K-2)/2\rfloor$ and $L_\nu=\log(e/\nu)$. Under any fixed feasible scale bounds,
\begin{equation}\label{eq:multilower}
 \Ag_{M,n}(\nu)\ge c\nu^{2l}.
\end{equation}
If one also imposes $R_K\le R_0$ uniformly across all families, the infimum over that restricted class satisfies
\begin{equation}\label{eq:loglower}
 \Ag^{(R_0)}_{M,n}(\nu)
 \ge c\left(\frac{\nu}{L_\nu^{\,n+k/2}}\right)^l .
\end{equation}
If every additional amplitude $r_j$ also has a common upper bound across families, the exponent $n+k/2$ can be replaced by $n+1/2$ in this further restricted class. The constants may depend on these extra bounds.

For $M\ge2$, let $d_0=\min(n,M-1)$. For sufficiently wide fixed scale bounds and all sufficiently small $\nu>0$,
\begin{equation}\label{eq:multiupper}
 \Ag_{M,n}(\nu)\le C\nu^{1/(n-d_0+1)} .
\end{equation}
\end{theorem}

The general bounds for several nodes do not match. For example, $M=n=2$ gives $c\nu^4\le\Ag_{2,2}(\nu)\le C\sqrt{\nu}$ without a common radius bound. A fixed image dimension within each family alone gives no bound uniform across families. For $M=1$ and $n\ge2$ the existence statement in Theorem~\ref{thm:min} carries no claim of disagreement approaching one.

\head{Proof dependencies}
The radius lower bound and the fixed-family claim follow in Section~\ref{sec:rank}. The one-node and several-node constructions supply the upper count for $M\ge2$ and the varying-family claim. Appendix~\ref{app:first} supplies the count for $M=1$. Appendix~\ref{app:integer} treats the empty prescription, and Appendix~\ref{app:edge} strengthens Theorem~\ref{thm:gap} for nodes approaching zero.

\section{Ranks and the fixed-family obstruction}\label{sec:rank}
\subsection{The endpoint on a common observation}
Write $\phi,\Phi$ for the standard Gaussian density and distribution function and set
\[
 d(y)=2\Phi(y)-1,\qquad \zeta(u)=d^{-1}(u)\quad(0\le u<1),\qquad
 a_0=d'(0)=\sqrt{2/\pi}.
\]
The velocity in \eqref{eq:flow} is bounded for a finite prior. Differentiating the finite Gaussian sum gives the spatial Jacobian $t\Cov_p(X\mid Z_t=z)$, bounded on each finite time interval. The flow is globally defined and invertible at finite times. Differentiating $\E_p f(tX+G)$ for a smooth compactly supported test function gives the continuity equation with this velocity. Transport along the unique characteristics gives the law of $\Psi_{p,t}(G)$ as the law of $Z_t$.

For $a>0$ the expected norm of $\partial_a(\Psi_{p,a}(G)/a)$ is at most $\E\norm{G}/a^2$. Indeed its numerator after multiplication by $a^2$ has the law of $-\E_p[G\mid Z_a]$. Integration on $[1,\infty)$ gives almost sure convergence. The limit has the law of $X$ by convergence in distribution. Inversion under the rule's own law gives a standard Gaussian initial point. Strictly positive observation densities transfer the exceptional null set to either law.

In orthogonal coordinates the posterior factors, and the perpendicular component has deterministic drift $b_0$. On each active axis the flow is odd and increasing, so the absolute rank is preserved. On the first axis write
\begin{align}
 P_i&=\sum_{j\le i}p_j,\quad P_0=0,\qquad S_p(u)=s_i\quad(P_{i-1}<u<P_i),\nonumber\\
 F_{p,t}(y)&=\sum_i p_i\{\Phi(y-tR_i)+\Phi(y+tR_i)-1\},\quad y\ge0 .\label{eq:fold}
\end{align}
The law of the normalized absolute coordinate tends to the atomic radius law. At each rank inside a mass interval, upper and lower quantile bounds then force the limiting radius to be $R_i$. Each other axis has a single radius. Consequently
\begin{equation}\label{eq:rank}
 J_{p,t}(Z_t)=B(Y)S_p\big(F_{p,t}(\abs{Y_1})\big)
 \quad\text{almost surely under either law.}
\end{equation}
Balance gives $\Prob_p(J_{p,t}\ne B)=1/2$. As $t\downarrow0$, both ranks converge almost surely to the same uniform variable under either data-generating law. Thus for every target, writing $Q_i=\sum_{j\le i}q_j$,
\begin{equation}\label{eq:zerorank}
 \int_0^1 \ind{S_p(u)=S_q(u)}\dd u\le\delta_b .
\end{equation}

\subsection{A scalar formula and the first two coefficients}
For $y\ge0$ define
\begin{align*}
 D_p(y,t)&=\sum_i p_i e^{-t^2R_i^2/2}\cosh(tR_i y),\\
 N_p(y,t)&=\sum_i p_i s_i e^{-t^2R_i^2/2}\sinh(tR_i y).
\end{align*}
The folded density is $d'(y)D_p(y,t)$. The first posterior label mean is $N_p/D_p$ on the positive half-line and has an odd extension. Each extra posterior factor is $\tanh(tr_j Y_j)$. Hence \eqref{eq:bayes} is equivalent to $N_p(y,t)>0$ for every $y,t>0$ in the signal window. In particular $s_K=+1$ by letting $y\to\infty$.

Put $G(t)=\prod_{j=2}^k \big(d(tr_j)/t\big)$ and $G_0=\prod_{j=2}^k(a_0r_j)$. Let $A_{1,p}$ denote the source correlation on the first axis. Independence gives
\begin{align}
 A_p(t)&=t^{k-1}G(t)A_{1,p}(t),&
 A_{\star,p}(t)&=t^{k-1}G(t)\sum_i p_i s_i d(tR_i).\label{eq:product}
\end{align}
The second moment $A_{\mathrm S,p}$ factors into the corresponding second moments. For the scalar source correlation define
\[
 H_{p,t}(y)=\sum_i p_i s_i\{\Phi(y-tR_i)-\Phi(y+tR_i)+d(tR_i)\}.
\]
This is the integral of $d'N_p$ from zero to $y$. Integration by steps gives
\begin{equation}\label{eq:primitive}
 A_{1,p}=s_K H_{p,t}(\infty)+
 \sum_{i<K}(s_i-s_{i+1})H_{p,t}\big(F_{p,t}^{-1}(P_i)\big).
\end{equation}
All finite cuts depend analytically on positive weights and real $t$ by the positive folded density. The expression is odd in $t$. Write $m_j=m_j(p)$ also for the corresponding sums above order $M$, and set
\[
 I_j(p)=\int_0^1 S_p(u)\zeta(u)^{2j+1}\dd u,\qquad
 \kappa_p=m_3(p)-3m_1m_2(p).
\]
Then
\begin{equation}\label{eq:cubic}
 [t]A_{1,p}=m_1 I_0(p),\qquad
 [t^3]A_{1,p}=\frac{\kappa_p}{6}I_1(p)
          +\left(m_1m_2-\frac{m_3}{2}\right)I_0(p).
\end{equation}
Indeed $F_{p,t}^{-1}(u)=y+t^2m_2y/2+O(t^4)$ at each fixed cut $y=\zeta(u)$. At a fixed argument the signed integrand has first terms $d'(y)\{tm_1 y+t^3m_3(y^3-3y)/6\}$. The boundary correction at order three is $m_1m_2y^2 d'(y)/2$. Its derivative is $m_1m_2(2y-y^3)d'(y)/2$. Combining these terms proves \eqref{eq:cubic}, including the infinite endpoint where the correction vanishes. This derivation only expands finitely many primitives.

The zero-signal Bayes coefficient gives
\begin{equation}\label{eq:mu}
 \mu=G_0 m_1/\eta\asymp 1,\qquad
 \mu I_0(p)=P(0)V_p(0).
\end{equation}
In particular, for one node $z$ the two branches at $z=T^2$ satisfy $\abs{I_0}\ge c\nu$. At $z=0$ they satisfy
\begin{equation}\label{eq:zero}
 I_0(p)=0,\qquad V_p(0)=\frac{\mu\,\kappa_p I_1(p)}{6m_1}.
\end{equation}

\subsection{Dimension and a uniform gap for fixed targets}
\begin{proof}[Lower count in Theorem~\ref{thm:min}]
The usual moment rows, including mass, form a Vandermonde system at the distinct signed radii. For $K\le M+1$ at most one weight vector is possible. For $K\ge M+2$ the balance row is independent. Otherwise a polynomial of degree at most $M$ equals $+1$ at all positive signed radii and $-1$ at all negative ones. Both groups occur. Rolle's theorem within each group gives at least $K-2>M-1$ derivative zeros, a contradiction. The affine dimension is therefore $K-M-2$ in this range. Opposite orientations require at least one free dimension.

For $n\ge1$ take a vector $\xi$ of ordered distinct interior nodes. For one branch let $p(\xi)$ be its selected vector and $a(p,z)=A_p(\sqrt z)$. Differentiating $a(p(\xi),\xi_i)=0$ gives
\[
 (D_p a(p(\xi),\xi_i))_{i=1}^n D_\xi p(\xi)
   =-\diag\big(\partial_z a(p(\xi),\xi_i)\big)_{i=1}^n .
\]
The right side is invertible by \eqref{eq:factor}. Hence $K-M-2\ge n$.
\end{proof}

\begin{lemma}[Comparison along a ray]\label{lem:ray}
At the minimum count for $n\ge1$, at any fixed separated interior target there is a $\lambda\ge c\nu^2$, with $0<\lambda\le1$, such that
\begin{equation}\label{eq:compare}
 \lambda q_i\le p_i\le\lambda^{-1}q_i\quad(1\le i\le K).
\end{equation}
The constant is uniform on compact sets of ordered distinct interior targets.
\end{lemma}
\begin{proof}
Choose a closed box of radius $r>0$ around the target with coordinate intervals separated by at least $2r$ and contained in the open window. The derivative argument gives full rank everywhere on this box, so the image of its interior is open in the feasible affine plane. Follow $p_a=p+a(p-q)$ from $a=0$ along the maximal initial segment contained in the compact positive-branch image of the box. Its right endpoint has $a>0$ and comes from the boundary. At a displaced node $t^2$ of that boundary point, $A_{p_a}(t)=0$ and $\abs{A_p(t)}\ge\nu\eta t^k r^n$.

In $p$ ranks, every cut of $p_a$ differs from its $p$ position by at most $2a$, since the folded CDFs and cumulative probabilities each differ by at most $a$. Thus the two rules differ with $p$ probability at most $2(K-1)a$. Hold the new rule fixed to change the joint law linearly, then use Cauchy--Schwarz to change the rule under $p$. This gives
\begin{align}
 \abs{A_{p_a}-A_p}
 &\le a(A_{\star,p}+A_{\star,q})
       +2\sqrt{A_{\mathrm S,p}}\sqrt{2(K-1)a}
 \le C\eta t^k\sqrt{a}\qquad(a\le1).\label{eq:ray}
\end{align}
Thus $a\ge c\nu^2$ in either case. Positivity gives $p_i>a q_i/(1+a)$. Applying the same argument from $q$ proves the claim.
\end{proof}

\begin{proof}[Fixed-family part of Theorem~\ref{thm:gap}]
In $p$ ranks put $v_i=P_i$ and $w_i=F_{p,t}(F_{q,t}^{-1}(Q_i))$, using endpoints zero and one. Inequality \eqref{eq:compare} holds for probabilities of all observation events too. Thus corresponding interval lengths are comparable by the factor $d_*=\lambda^2$. Write $M_i=\max(v_i,w_i)$, $L_i=\min(v_i,w_i)$ and $e_i=(L_i-M_{i-1})_+$. Each $e_i$ contributes to agreement. Comparison of prefixes and suffixes yields
\[
 d_*M_i\le L_i\le M_{i-1}+e_i,\qquad
 d_*(1-L_{i-1})\le 1-M_{i-1}\le 1-L_i+e_i.
\]
Iterating from the ends gives $M_j\le d_*^{-j}\sum_{i\le j}e_i$ and $1-L_j\le d_*^{-(K-j)}\sum_{i>j}e_i$. For $K=2h$ use $1\le M_h+1-L_h$, and for $K=2h+1$ use $1\le M_h+e_{h+1}+1-L_{h+1}$. Thus $\sum e_i\ge d_*^{\lfloor K/2\rfloor}$. Reversing the observation law gives the same bound. The constants stay uniform as long as the box radius is bounded away from zero.
\end{proof}

\section{Necessary bounds for one node}\label{sec:lower}
Write $\delta=\delta_b$, $z=x_1$ and $K=M+3$. The affine plane of weights is now a line. At any two targets the selected weights satisfy
\begin{equation}\label{eq:line}
 p'=p+a(p-q),\qquad q'=q+a'(p-q).
\end{equation}
In this section we allow the names of the branches to be interchanged.

\subsection{Paired cuts}
\begin{lemma}\label{lem:pairing}
Suppose \eqref{eq:zerorank} holds for every $z\in[0,T^2]$ with $\delta<1/2$. Then
\begin{equation}\label{eq:pair}
 \max(\abs{a},\abs{a'})\le C_K\delta,\quad
 \max\{\abs{P'_i-P_i},\abs{Q'_i-Q_i}\}\le C_K\delta\abs{P_i-Q_i}.
\end{equation}
Only continuity of the selections, a common sign list and \eqref{eq:line} are needed.
\end{lemma}
\begin{proof}
Keep the $m$ cuts at which the sign changes, retaining their original indices. Write $D_i=P_i-Q_i$. Disagreement is contained in the union of the intervals joining corresponding cuts, so $\sum\abs{D_i}\ge1-\delta$. Sort the two lists together with $0,1$. Pair consecutive entries starting with the first two. The sum of within-pair distances equals agreement, because the signs initially coincide and each cut flips their relative sign. Ties admit either order.

First take two targets admitting the same ordering. If a uniform bound failed, a sequence would have $h=\max(\abs a,\abs{a'})>0$ and $\delta/h\to0$. Since $\max\abs{D_i}\ge1/(2m)$, we have $h\le2m$ and $\delta\to0$. Pass to limits of the cuts, the ordering and $(a,a')/h\to(\alpha,\beta)$ with $\abs\alpha=1$ after interchange. Each pair is within $\delta$ at both targets. Taking the limit of its positions and then of its displacements divided by $h$ shows that every element of the following multiset has even multiplicity.
\[
 (0,0),\quad (1,0),\quad(P_i,\alpha D_i),\quad(Q_i,\beta D_i).
\]
For $\beta\ne0$, all zero-velocity cuts come in identical pairs from $D_i=0$, leaving two distinct single endpoints. For $\beta=0$, the nonzero-velocity $P_i$ must pair among themselves with equal $P_i$ and $D_i$. Their corresponding $Q_i$ also coincide in pairs. Deleting those and the pairs for $D_i=0$ gives the same contradiction.

The weak orderings define a finite closed cover of the connected target interval. The intersection graph of its nonempty sets is connected. Along a simple chain of this graph, pass through intersection points and apply the preceding bound on each set. Since $\norm{p-q}_1\le2$, the two weight vectors move by at most $C_K\delta$ in total. The initial lower bound on $\max\abs{D_i}$ gives the first assertion of \eqref{eq:pair}. Taking prefixes in \eqref{eq:line} gives the second for all cuts.
\end{proof}

\subsection{The Gaussian tail}
For $0<w\le1/2$ the elementary Gaussian tail bounds give
\begin{equation}\label{eq:tail}
 \zeta(1-w)\sim\sqrt{2\log(1/w)},\qquad
 \int_{1-w}^{1}\zeta(u)\dd u=d'(\zeta(1-w))\le C w\sqrt{\log(e/w)}.
\end{equation}
Indeed integration by parts bounds $1-\Phi(y)$ between $\phi(y)y/(1+y^2)$ and $\phi(y)/y$ for $y>0$. Among intervals of fixed length the last interval maximizes the integral.

At target zero let $s=(\log(e/\delta))^{-1/2}$ for small $\delta$. Take the first retained index where either cut exceeds $1-s$. Say it is $P_i$. If there is none, take either branch. Follow the $Q$ cuts from zero to target $T^2$. Each $Q_j\le1-s$ sweeps a distance $O(\delta)$ by Lemma~\ref{lem:pairing}, on which $\zeta\le C\sqrt{\log(e/s)}\le C H(\delta)$. Each $Q_j>1-s$ also has $P_j>1-s$, so its displacement is $O(\delta s)$. The last-interval bound makes its integral at most $C\delta s\sqrt{\log(e/(\delta s))}\le C\delta$. Changes in $S_q$ are supported on the swept intervals. Equations \eqref{eq:mu}--\eqref{eq:zero} give
\begin{equation}\label{eq:double}
 \nu\le C\delta H(\delta),\qquad \delta\ge c\nu/H(\nu).
\end{equation}
For the inversion, $vH(v)$ is increasing near zero and $H(c\nu/H(\nu))/H(\nu)\to1$ for each fixed $c>0$. A larger $\delta$ already satisfies the bound after reducing $c$.

\subsection{Three intervals and the four-radius case}
Let $g(v)=\int_0^v\zeta(u)\dd u$ and
\[
 C(v)=g(1)+2g(v)-2g(v+1/2),\qquad 0\le v\le1/2 .
\]
This strictly decreasing function has opposite signs at its endpoints. Denote its zero by $u$ and put $z_* = 1/2-u$. Strict convexity of $\zeta$ gives $C(1/4)>0$ by comparing the outer quarters with the inner two, so $1/4<u<1/2$. A balanced three-interval sign list $(+,-,+)$ with $I_0=0$ must have masses $(u,1/2,z_*)$. Its $I_1=I$ is strictly positive. Subtract the line interpolating $y^3$ at the two positive cut values. The residual has the required signs and the subtracted line integrates to zero against the step. Negating the list negates $I_1$.

Suppose $K=4$ and $\delta\to0$ along admissible batches, allowing $\nu$ to vary. At target zero, extract limiting masses and a fixed sign list. Equation \eqref{eq:zerorank} forces complementary limiting steps almost everywhere. Balance and $I_0=0$ require at least two interior changes in each. At both ends at least one branch must lose its end interval. Each can lose only one. Since $s_4=+1$, the list is $(-,+,-,+)$ and, after interchange,
\[
 p\longrightarrow(0,u,1/2,z_*),\qquad
 q\longrightarrow(u,1/2,z_*,0).
\]
Put $\Delta=R_4-R_1$. Pass to limits $g_i$ of successive spacings divided by $\Delta$. They sum to one. The common first moment gives $z_*(g_2+g_3)=u(g_1+g_2)$.

For fixed $w>0$ evaluate $N_q$ at $y=w/(t\Delta)$ and let $t\downarrow0$ within each batch. This yields $\sum q_i s_i\sinh(R_i w/\Delta)\ge0$. Multiply by $2e^{-R_3 w/\Delta}$. If $g_2>0$, the second term has upper limit at most $e^{-g_2w}$, the fourth vanishes, the first is nonpositive and the third has upper limit at most $-z_*(1-e^{-2g_2w})$. Taking $w$ sufficiently large contradicts positivity. Thus $g_2=0$, $g_1=1-2u$ and $g_3=2u$.

Set $A=R_2-R_1$, $E=R_4-R_2$ and $W_*=(R_2+\Delta)\Delta^2$. Expanding $\kappa$ about $R_2$, balance cancels the cubic and the common definition of $m_1$ cancels the quadratic in $R_2$. Since $R_3-R_2=o(\Delta)$, the two expansions are
\begin{align*}
 \kappa_p&=z_*\{(3-6z_*)R_2 E^2+(1-3z_*)E^3\}+o(W_*),\\
 \kappa_q&=u\{(6u-3)R_2 A^2+(1-3u)A^3\}+o(W_*).
\end{align*}
The errors hold for arbitrary $R_2/\Delta$ by homogeneity of the two remaining coefficients. The first expression is at least $cW_*$. The second is at most $-cW_*$ since $A\le R_2$ and $6u-3+\max(1-3u,0)<0$. But $I_1(p)\to I$ and $I_1(q)\to-I$. Equation \eqref{eq:zero} gives the same sign for both quotients, a contradiction. This proves a positive absolute gap even as the quotient requirement weakens.

\subsection{The only possible tail arrangement at five radii}
Assume that the linear bound fails. Then $\delta\to0$ and $\nu/\delta\to\infty$ along a sequence of batches. Both branches must change $I_0$ by much more than $\delta$ between targets zero and $T^2$. Thus each has a sign-changing cut tending to one at target zero by \eqref{eq:pair}. Pass to subsequences and work at that target.

The limiting steps are complementary and each has at least two interior changes. One branch loses its first interval as well as its last. It therefore needs all four cuts to change sign before passage to the limit. The list is $(+,-,+,-,+)$. That branch has exactly two limiting changes. The other must retain its first interval, have the opposite limiting final sign and also lose a terminal interval. Hence its last two cuts tend to one. The three-interval calculation gives
\begin{equation}\label{eq:five}
 p\to(u,1/2,z_*,0,0),\qquad q\to(0,u,1/2,z_*,0).
\end{equation}
Write $\tau=p_5$, $w=q_5$. For $q$ only the fourth cut can produce a change in $I_0$ larger than order $\delta$. Its motion is bounded by $C\delta\abs{\tau-w}$. If $\tau\le2w$ this contributes at most $C\delta w\sqrt{\log(e/w)}=O(\delta)$. Thus $\tau>2w$ eventually. By \eqref{eq:tail},
\[
 \nu\le C\delta+C\delta\tau\sqrt{\log(e/(\delta\tau))},\qquad
 \tau\sqrt{\log(e/\delta)}\to\infty .
\]
The second conclusion uses boundedness of $\tau\sqrt{\log(1/\tau)}$. In particular $\delta/\tau\to0$. Now $Q_3<P_3\le P_4<Q_4$ and the first interval of $q$, the fourth of $p$ and the last of $q$ give disjoint agreement sets. Consequently
\begin{equation}\label{eq:small5}
 q_1+p_4+q_5\le\delta,\qquad
 \tau\sqrt{\log(e/\delta)}\to\infty.
\end{equation}
The limits of $I_1$ have opposite signs and magnitude $I$. By \eqref{eq:zero}, $\kappa_p$ and $\kappa_q$ have the same sign, and for $m=m_1$,
\begin{equation}\label{eq:kappalim}
 c\nu\le\abs{\kappa_v}/m\le C\quad(v=p,q).
\end{equation}

\subsection{The common second moment at five radii}
Write the radii as $(r-a,r,r+b_1,r+c,r+\ell)$ with $0<b_1<c<\ell$ and $0<a<r$. Set $X_i'=R_i-r$ and $h_i=p_i-q_i$. Here $c$ denotes a spacing, and constants in lower bounds carry subscripts. The first moment gives $\sum h_i X_i'=2h_4 c$. The two common moments give
\begin{align}
 h_1 a&=h_3 b_1-h_4 c+h_5\ell,\nonumber\\
 4r\abs{h_4}c+\abs{h_3}b_1^2+\abs{h_4}c^2
 &=h_1 a^2+h_5\ell^2.\label{eq:moment5}
\end{align}
We have $h_1\to u$, $h_3\to-u$, $h_4\to-z_*$ and $h_5\asymp\tau$. Since $z_*<u$, the bound
$h_1a^2\le(1+\eps)h_4^2 c^2/h_1+C_\eps\tau^2\ell^2$
allows absorption into the left side of \eqref{eq:moment5} for small fixed $\eps$. The reverse bound follows from $b_1<c$. Together they yield
\begin{equation}\label{eq:spacing}
 c(r+c)\asymp\tau\ell^2,\quad a+c\le C\sqrt\tau\,\ell,\quad
 m\le C\sqrt\tau\,\ell,\quad \sum p_i (X_i')^2\le C\tau\ell^2 .
\end{equation}
For $v=p,q$ put $B_v=\sum v_i s_i(X_i')^2$ and $\bar X_v=\sum v_i X_i'$. Expanding about $r$ gives
\begin{align*}
 \kappa_v&=3r(B_v-2m\bar X_v)+\sum v_i s_i(X_i')^3-3m\sum v_i (X_i')^2,\\
 B_v-2m\bar X_v&=2\sum_{i<j,\ s_i=s_j=+1} v_i v_j(X_i'-X_j')^2-2v_2v_4 c^2 .
\end{align*}
The second identity is the difference of the two within-sign variance contributions, using mass $1/2$ in each group.

For $p$ the pair $(1,5)$ contributes at least $c_1\tau\ell^2$, and the negative term has magnitude $O(\delta c^2)$. Its cubic part is $\tau\ell^3+O(\tau^{3/2}\ell^3)$ by \eqref{eq:spacing}. Only $-p_4c^2$ is negative in $B_p$. Hence
\begin{equation}\label{eq:kp}
 B_p\asymp\tau\ell^2,\qquad \kappa_p\asymp(r+\ell)\tau\ell^2>0.
\end{equation}
For $q$ every positive pair involves $q_1$ or $q_5$ and the negative term is at most $-c_2c^2$. In the cubic part move all positive mass to the third point, also recomputing $m$. The error is $O(\delta\ell^3)$. With $\lambda=q_4\to z_*<1/4$ the resulting expression is
\[
 -b_1^3/4-\tfrac32\lambda b_1c(c-b_1)-\lambda(1-3\lambda)c^3\le-c_3 c^3.
\]
Since the signs must agree,
\[
 0<\kappa_q\le C\delta(r+\ell)\ell^2-c_4(r+c)c^2 .
\]
Using \eqref{eq:spacing} and \eqref{eq:kp} gives
\begin{equation}\label{eq:smallspread}
 \frac{\kappa_q}{\kappa_p}\le C\frac{\delta}{\tau},\qquad
 c\le C\frac{\delta}{\tau}(r+\ell),\qquad
 \frac{\ell}{r+\ell}\le C\frac{\sqrt\delta}{\tau}.
\end{equation}
Thus $\ell/r\to0$. A bound on $\kappa_p/m$ independent of $\tau$ would still leave the factor $1/\tau$ in the comparison. We use a fixed positive signal to remove it.

\subsection{A positive signal and the true rank at five radii}
All radii now lie in $[r/2,2r]$. Expand $d(TR_i)$ about $Tr$ in \eqref{eq:product}, using balance, \eqref{eq:kappalim}, \eqref{eq:spacing} and \eqref{eq:kp}. This gives
\[
 0<\frac{\sum p_i s_i d(TR_i)}{Tm}
 \le C_T e^{-T^2r^2/8}
       \left(1+(r+\ell)\frac{\sum p_i(X_i')^2}{m}\right)
 \le C e^{-T^2r^2/8}.
\]
The normalized Bayes advantage at $T$ is the left side times $\mu G(T)/G_0$. By concavity of $d$ on the positive axis and \eqref{eq:scales},
\begin{equation}\label{eq:rbound}
 r\le C,\qquad 1\ge G(t)/G_0\ge G(T)/G_0\ge c_5>0 .
\end{equation}
Compare $p$ with its branch at target $t^2$ at the same signal $t$. The second correlation is zero. Lemma~\ref{lem:pairing} and the argument of \eqref{eq:ray}, with $\abs a$ in place of $a$, imply
\begin{equation}\label{eq:rankupper}
 \frac{\abs{A_p(t)}}{\eta t^k}\le C\sqrt\delta,\qquad
 \frac{\abs{A_{1,p}(t)}}{tm}\le C\sqrt\delta .
\end{equation}

For the reverse estimate put $k_t(R,y)=e^{-(tR)^2/2}\sinh(tRy)/t$. Taylor expansion in $R$ gives, in $L^1(d'(y)\dd y)$,
\begin{equation}\label{eq:kernel}
 m^{-1}\sum p_i s_i k_t(R_i,y)=
 k_t'(r,y)+\frac{B_p}{2m}k_t''(r,y)+O_{L^1}(\ell/r).
\end{equation}
The third derivative has a common integrable exponential envelope by \eqref{eq:rbound}, so the error is bounded by $C\ell\sum p_i(X_i')^2/m\le C\ell/r$. Let $a_*=tr$ and let $Y(a_*,u)$ be the quantile of the pure radius $r$ folded law $F^r$. Implicit differentiation gives $\partial_{a_*}Y=\tanh(a_*Y)$, $Y(0,u)=\zeta(u)$. Divide the first and second derivatives in \eqref{eq:kernel} by the relative density $e^{-a_*^2/2}\cosh(a_*Y)$. The results are $H_1$ and $rt^2H_2$, where
\begin{align*}
 H_1&=Y-a_*\tanh(a_*Y),\\
 H_2&=(Y^2-1+a_*^2)\tanh(a_*Y)/a_*-2Y.
\end{align*}
Because $Y\le\zeta+a_*$, fixed-order derivatives have integrable polynomial envelopes for bounded $a_*\ge0$. At zero use $\tanh v/v=\int_0^1\sech^2(sv)\dd s$. The differential equation gives
\begin{align*}
 Y&=\zeta+\tfrac12a_*^2\zeta+a_*^4(\zeta/8-\zeta^3/12)+O_{L^1}(a_*^6),\\
 H_1&=\zeta-a_*^2\zeta/2+a_*^4(\zeta^3/4-3\zeta/8)+O_{L^1}(a_*^6),\\
 H_2&=\zeta^3-3\zeta+O_{L^1}(a_*^2).
\end{align*}
Here the norm is over uniform ranks. Since $I_0(p)=0$ and $I_1(p)>I/2$, integration against $S_p$ gives lower bounds $c_6a_*^4$ and $c_6$ for $H_1$ and $H_2$ at small $a_*$. The two terms have the same sign.

The actual step in \eqref{eq:kernel} uses $F_{p,t}$ in place of $F^r$. Their uniform difference is $O(\ell)$ by Lipschitz dependence on the translation. The resulting disagreement set in pure ranks has length $O(\ell)$. Since $rB_p/m\le C$ and both $H_j$ have bounded $L^2$ norms, the loss is $O(\sqrt\ell)$. Choose a fixed $0<t_0\le T$ with $t_0 r$ in the expansion interval for every $r$ allowed by \eqref{eq:rbound}. We obtain
\[
 \frac{A_{1,p}(t_0)}{t_0m}
 \ge c_7\left((t_0r)^4+t_0^2 rB_p/m\right)-C(\ell/r+\sqrt\ell).
\]
Now $\kappa_p\asymp rB_p$. Equations \eqref{eq:small5}, \eqref{eq:smallspread} and \eqref{eq:rankupper} imply
\[
 \kappa_p/m\le C(\sqrt\delta+\ell/r+\sqrt\ell)=o(\tau).
\]
Indeed $\tau^{-1}=o(\sqrt{\log(e/\delta)})$ while $\ell/r\le C\sqrt\delta/\tau$ and $r\le C$. This yields $c_8\nu\le\kappa_q/m\le C(\delta/\tau)o(\tau)=o(\delta)$, a contradiction. This proves all lower bounds in Theorem~\ref{thm:main} for individual admissible batches without a uniform radius hypothesis.

\section{Constructions attaining the one-node bounds}\label{sec:construct}
Fix $M\ge2$. All choices of small positive $\eps$ precede the choice of bit depth. Set
\[
 L=\log(e/\eps),\quad J=\sqrt{\log L},\qquad
 (d_0,H_*)=\begin{cases}(1,1),&M=2,\\(2,J),&M\ge3.\end{cases}
\]
Use $N=d_0+3$ alternating core intervals ending in a positive sign and $M-d_0$ positive exterior radii. We first work entirely on uniform ranks. The ideal core centers $p,q$ have balance, $I_0=0$ and
\begin{equation}\label{eq:centers1}
 I_1(p)\to I,\quad I_1(q)\to-I,\quad
 \int_0^1\ind{S_p=S_q}\dd u=O(\eps).
\end{equation}
We choose increasing positive ratios $C_i$ with $h=p-q$ satisfying
\begin{equation}\label{eq:mcore}
 \sum_{i=1}^N h_i(s_i C_i)^j=0\quad (1\le j\le d_0).
\end{equation}
On a segment through either center in direction $h$, let $v_i$ be the moving cumulative mass and $D_i=\sum_{j\le i}h_j$. Its derivative is
\begin{equation}\label{eq:slope}
 \partial_\theta I_0=2\sum_{i<N}s_i D_i\zeta(v_i).
\end{equation}
Both segments will have half-width at most $C\eps$, stay strictly positive and give opposite endpoint values of $I_0$ of magnitude at least $c\eps H_*$.

\subsection{Four core intervals}
For $M=2$ take $s=(-,+,-,+)$,
\[
 W(a,b)=(a,b,1/2-a,1/2-b),\qquad
 p=W(\eps,b),\quad q=W(a,1/2-w),\quad w=\eps/\sqrt L.
\]
Here $I_0(W)=g(1)-2g(a)+2g(a+b)-2g(1/2+b)$. Set $I_0=0$ in each branch. At the limiting solutions $b=a=u$, the derivatives in the unknowns tend to $C'(u)$ and $-C'(u)$, respectively. The tail error is $O(w\sqrt{\log(e/w)})=O(\eps)$, so both unknowns differ from $u$ by $O(\eps)$. This proves \eqref{eq:centers1}.

At $p$, \eqref{eq:slope} tends to
\begin{equation}\label{eq:velocity}
 2\{z_*\zeta(1/2+u)-\zeta(u)/2\}\in(0.098,0.100).
\end{equation}
Appendix~\ref{app:arithmetic} gives a rational check. On $\abs\theta\le c_1\eps$ the convergence is uniform for small fixed $c_1$. At $q$ use $\abs\theta\le c_1 w$. Its last interval has length $w_\theta\asymp w$, and the last cut contributes $2(z_*+o(1))\zeta(1-w_\theta)$, of order $\sqrt L$. The other terms are bounded. This proves the endpoint bounds with positive weights. Choose $C_1=1$ and successive gaps $1,1,\ell$. Equation \eqref{eq:mcore} is a small perturbation of $-u+(z_*-u)+z_*\ell=0$. Its solution tends to $(2u-z_*)/z_*>0$.

\subsection{Five core intervals and two different tails}
For $M\ge3$ take $s=(+,-,+,-,+)$ and fix $\gamma>0$. Set
\begin{align*}
 \tau&=\gamma J/\sqrt L,\\
 p&=(v,1/2-\eps,1/2-v-\tau,\eps,\tau),\\
 q&=(\eps,v,1/2-\eps-w,1/2-v,w).
\end{align*}
Both are balanced. The first equation $I_0(p)=0$ becomes
\[
 C(v)=2\int_{1-\tau-\eps}^{1-\tau}\zeta
        -2\int_{1/2+v-\eps}^{1/2+v}\zeta .
\]
Because $\zeta(1-\tau)\sim J$, the right side near $u$ equals $(2+o(1))\eps J$ and has $v$ derivative $O(\eps)$. Thus there is a unique nearby solution with $u-v\sim 2\eps J/\abs{C'(u)}$. At $w=0$, $I_0(q)=-C(v)+O(\eps)$. Increasing $w$ adds
\[
 2\int_{1-w}^1\zeta-2\int_{1/2+v-w}^{1/2+v}\zeta
 \sim 2w\sqrt{2\log(1/w)} .
\]
This strictly increasing quantity gives a solution of $I_0(q)=0$ with
\begin{equation}\label{eq:wsmall}
 w\sim\frac{\eps J}{\sqrt{2L}}=\frac{\eps\tau}{\gamma\sqrt2}.
\end{equation}
Although $u-v$ is of order $\eps J$, both branches use the same $v$. Their main internal cuts differ by $\eps$ and $\abs{\eps-w}$. The first, penultimate and final exceptional intervals cost at most $2\eps+w$ in addition. This proves \eqref{eq:centers1}.

Here $D_3\to z_*$ and $D_4=w-\tau$. On both segments $\abs\theta\le c_1\eps$, a small fixed $c_1$ keeps each short interval at least a positive fraction of its central length by \eqref{eq:wsmall}. Uniformly there,
\begin{align*}
 \partial_\theta I_0(p+\theta h)&=(2z_*+o(1))J,\\
 \partial_\theta I_0(q+\theta h)&=(2\sqrt2\,\gamma+o(1))J .
\end{align*}
In the first line the third cut has tail distance comparable to $\tau$ and the fourth contributes $O(\tau J)$. In the second the fourth term grows as $2\tau\sqrt{2L}$ and the others are bounded. These are the required endpoint estimates.

For the two moments take $(C_i)=(1-a,1,1+c/2,1+c,2)$. The equations reduce to
\[
 -h_1a+h_3c/2-h_4c+h_5=0,\qquad
 4h_4c+h_1a^2+h_3c^2/4+h_4c^2+h_5=0.
\]
Since $h\to(u,z_*,-u,-z_*,0)$ the Jacobian at the limiting origin is invertible. With $h_5\sim\tau$ we obtain
\[
 c\sim\tau/(4z_*),\qquad a=(\tau+(z_*-u/2)c)/u+o(\tau).
\]
Both are positive since $0.3101<u<0.3102$.

\subsection{A limiting signal kernel}
Take a small fixed $a_*>0$ and a rational $\rho$ with
\begin{equation}\label{eq:rho}
 a_*\eps H_*\le\rho^2\le 2a_*\eps H_*.
\end{equation}
The last exterior radius will have mass asymptotic to $\eta/\rho$ for fixed $\eps$. Its limiting normalized kernel is
\[
 B(x,S)=e^{-\rho^2 x/2}\int_0^1 S(u)
 \frac{\sinh(\rho\sqrt x\,\zeta(u))}{\rho\sqrt x}\dd u,\qquad x=t^2.
\]
The integrand uses its continuous value at zero. Half-normal exponential moments give, uniformly on the closed window,
\begin{equation}\label{eq:Bx}
 B(0,S)=I_0,\qquad B_x=\rho^2\left(I_1/6-I_0/2+O_T(\rho^2)\right).
\end{equation}
Thus $B_x$ has opposite signs and magnitude comparable to $\rho^2$ on the two respective segments. Differentiating in $\theta$ replaces $\zeta(v_i)$ in \eqref{eq:slope} by the corresponding kernel. Each cut value is $O(\sqrt L)$, so the relative error of each nonzero term is $O_T(\rho^2 L)=o(1)$. The estimates of the dominant terms above, including the nonzero limit \eqref{eq:velocity}, give the same signs and orders for $B_\theta$. At either endpoint $\abs{B(z,S)-I_0}\le C_T\rho^2$. Choose $a_*$ small enough to preserve opposite endpoint signs for every $z\in[0,T^2]$. Each branch has exactly one parameter solving $B(z,S)=0$, analytic in $z$. The signed quotient by $x-z$ is comparable to $\rho^2$ by integration of $B_x$.

\subsection{Exact moments after discretization}\label{sec:eliminate}
We give a version that also allows signed exterior radii for Section~\ref{sec:multi}. All actual probabilities are positive. Let $m_o$ be the number of exterior points, $\xi_j$ their signed rational radii with distinct absolute values, and $w_j^0$ their baseline masses. Approximate each core ratio by a sufficiently close rational $C_i'$. The unscaled signed core locations are $y_i=s_i\ell_0 C_i'$ with $\ell_0\asymp_\eps D^{-1}$. The final common scaling $s\le1$ tends to one, as specified in Appendix~\ref{app:integer}. For each exterior mass choose an index $i(j)$ of the same sign in a core interval of positive limiting mass at fixed $\eps$. Write $v$ for the core vector before subtracting those masses and $v_i'=v_i-\sum_{i(j)=i}w_j$ for the actual core masses. Normalization and balance apply to $v$.

Fix moments of orders $1$ through $m_o$ at their exterior baseline values before scaling. Solve
\begin{equation}\label{eq:external}
 \sum_{j=1}^{m_o}(\xi_j^a-y_{i(j)}^a)w_j=
 \sum_{j=1}^{m_o}\xi_j^a w_j^0-\sum_i v_i y_i^a,\qquad 1\le a\le m_o .
\end{equation}
The limiting matrix is an invertible Vandermonde matrix times a nonsingular diagonal. Thus $w=w^0+O_\eps(\ell_0)$ and its first derivatives in $v$ are $O_\eps(\ell_0)$. Our baseline masses dominate $\ell_0$. The remaining moment conditions are equivalent to
\begin{equation}\label{eq:remaining}
 \sum_i v'_i(s_i C_i')^a\prod_{j=1}^{m_o}(1-y_i/\xi_j)=d_a,\qquad
 1\le a\le M-m_o .
\end{equation}
In fact these are evaluations of polynomials vanishing at every exterior location with successive degrees $m_o+1,\ldots,M$ and nonzero leading coefficients. The $d_a$ are fixed before target selection. The common final scaling preserves all equalities.

For one node let $m_o=M-d_0$, choose the exterior radii positive and increasing in $[\rho/2,\rho]$, the last equal to $\rho$. Give the last point baseline mass $\eta/\rho$ and the others $\eta^2$. Use the last core interval as donor. Set $d_a$ equal to the common ideal core moments from \eqref{eq:mcore}. At the ideal limit, normalization, balance and \eqref{eq:remaining} have nullspace spanned by $h$, by the rank argument of Section~\ref{sec:rank}. Add a linear coordinate with value one on $h$ and prescribe its value along the ideal segments. The square affine system has a unique solution arbitrarily close to the ideal one in value and $\theta$ derivative. First choose the rational ratios sufficiently close, then take all sufficiently large bit depths. This preserves strict positivity, including the donor after subtraction.

\subsection{Transfer to the observed ranks}
For one node all exterior intervals have the final core sign. Formula \eqref{eq:primitive} therefore uses only the internal core cuts, in a compact subinterval of $(0,1)$ for fixed $\eps$. The folded law converges to $d$ there with positive limiting density. The divided primitive $H_{p,t}/t$ is analytic in $x=t^2$ at zero by oddness. The core contributes $O_\eps(\ell_0)$ to this primitive and the other exterior radii contribute $O_\eps(\eta^2+\ell_0)$ apart from the last. The same bounds hold for one derivative in $x$ or $\theta$, by the finite Gaussian formulas and implicit differentiation of the interior cuts. Thus
\begin{equation}\label{eq:limit}
 \lim_{C'\to C}\lim_{b\to\infty}\frac{A_{1,p}(t)}{\eta t}
     =B(x,S)\quad\text{in }C^1_{x,\theta}.
\end{equation}
The iterated limit is used only to fix a tolerance. It lets us choose one rational approximation and then all sufficiently large bit depths. The strict margins for monotonicity and endpoint signs persist. Each actual branch has a unique local analytic choice over the closed target interval. The integral formula for a divided difference preserves the quotient bound. Use extra amplitudes $s$ to obtain a uniformly bounded positive factor $G(t)$.

For every odd $j\ge1$ the last point contributes at least $(\eta/2)\rho^{j-1}e^{-T^2/2}$ to the tilted signed moment after removing $s^j$, since $\rho<1$. All negative terms have total magnitude at most $\max_i(\ell_0 C_i')\rho^{j-1}$. This proves \eqref{eq:bayes} for all observations simultaneously. Moreover $\sum p_iR_i\le C\eta$ and $\sum p_i s_i d(tR_i)\asymp\eta t$ by the last point and the negligible core. The relative density is bounded below and $\abs{N_p}\le C\eta t\abs y e^{T\abs y}$. Squaring and integrating gives the upper bound in \eqref{eq:scales} for the first axis. Jensen's inequality gives the lower bound. Each extra axis contributes factors of orders $t$ and $t^2$ to the Bayes and second-moment scales, by the formula for $\tanh$ and Jensen's inequality. These constants are independent of $\eps$.

Finally $\norm{F_{p,t}-d}_\infty,\norm{F_{q,t}-d}_\infty\le C_T\eta$ by the first absolute moment bound. Transporting cuts to the other observation law thus moves each by at most $2C_T\eta$. The ideal agreements, segment motions and rational approximation errors cost $O(\eps)$ if the latter errors are chosen below $\eps$. Hence in every sufficiently large batch
\begin{equation}\label{eq:sufficient}
 \delta_b\le C\eps,\qquad c\eps H_*\le\sigma V_p(x)\le C\eps H_*.
\end{equation}
Choose $\eps=A\nu$ for $M=2$ and $\eps=A\nu/H(\nu)$ for $M\ge3$, with $A$ a sufficiently large fixed constant. In the latter case $J/H(\nu)\to1$. This proves the upper bounds for $M\ge2$. For $M=1$ a single feasible family in Appendix~\ref{app:first} and the bound $\delta_b\le1$ suffice. The order comparison in Theorem~\ref{thm:main} is now proved.

\section{Several nodes}\label{sec:multi}
\subsection{Two necessary estimates}
Fix $n\ge2$ and $l=\lfloor(K-2)/2\rfloor$. Choose distinct positive interior nodes sufficiently close to zero, with a separated box as in Lemma~\ref{lem:ray}. By \eqref{eq:mu}, $\abs{I_0}\le C\abs{P(0)}$ at its center. Choose this upper bound below half the absolute value of $I_0$ for a balanced step with just one sign change. The choice is independent of $\nu$.

Use all $K$ original intervals in the common zero-signal rank. The prefix and suffix argument of Section~\ref{sec:rank} now uses $\lambda$ directly in place of $\lambda^2$, because we need no change of observation law. With $U_i=\max(P_i,Q_i)$ and $W_i=\min(P_i,Q_i)$,
\begin{equation}\label{eq:middle}
 U_j\le\lambda^{-j}\delta_b,\qquad 1-W_{K-j}\le\lambda^{-j}\delta_b .
\end{equation}
If $\delta_b=o(\lambda^l)$ along a sequence of batches, the first and last $l$ intervals disappear in both limits. At most three indices remain. The limiting steps are complementary by \eqref{eq:zerorank}. Balance and the choice of $I_0$ require each to have at least three intervals of positive mass. With just three possible indices their first surviving intervals overlap with the same sign, a contradiction. Taking $\lambda=c\nu^2$ proves \eqref{eq:multilower}.

For the improvement assume $R_K\le R_0$ uniformly across families. For brevity write $N_t=N_p(\cdot,t)$, $A_{\star,1}(T)=\int_{\R}\phi(y)\abs{N_T(y)}\dd y$ using the odd extension. The function $N_T$ solves
\[
 \prod_{i=1}^K(\partial_y^2-T^2R_i^2)N_T=0 .
\]
The coefficients range in a compact set, including possible collisions. For unit initial derivative vectors up to order $2K-1$ the $L^1[-1,1]$ norm of the solution is bounded below by compactness, continuity and uniqueness. The companion first-order system now gives
$\abs{N_T^{(j)}(0)}\le C B^j A_{\star,1}(T)$ for all $j\ge0$. Expanding the change of Gaussian tilt and the hyperbolic sine yields
\begin{align*}
 N_t(y)&=\sum_{\substack{u\ge1\ \mathrm{odd}\\v\ge0}}
 N_T^{(u+2v)}(0)\frac{(ty/T)^u}{u!}\frac{((1-t^2/T^2)/2)^v}{v!},\\
 \abs{N_t(y)}&\le C t\abs y e^{Ct\abs y}A_{\star,1}(T).
\end{align*}

Divide the entire original node box by $L_\nu=\log(e/\nu)$. At its boundary root $t\asymp1/\sqrt{L_\nu}$ and the original advantage divided by $\eta t^k$ is at least $c\nu/L_\nu^n$. Let $a$ be the ray length as before. In the rule-change integral the event depends on the first absolute observation alone. The other axes contribute $\prod_{j\ge2}d(tr_j)\le\prod_{j\ge2}d(Tr_j)$. The latter product times $A_{\star,1}(T)$ is at most $C\eta$ by \eqref{eq:scales}. The first relative density is at least $e^{-T^2 R_0^2/2}$. Thus, on $\abs y\le A\sqrt{L_\nu}$, the normalized rule-change integral is at most $C_A a L_\nu^{k/2}$ by its $O(a)$ event probability. Beyond that interval it is at most $C L_\nu^{(k-1)/2}e^{-A^2 L_\nu/4}$ by Gaussian integration. A fixed large $A$ makes this smaller than half the root lower bound. The law-change term is $O(a)$. We obtain $a\ge c\nu/L_\nu^{n+k/2}$ in either direction. If also $r_j$ are uniformly bounded across families, $d(tr_j)/d(Tr_j)\le C t$ uniformly, gaining $t^{k-1}$ and replacing $k/2$ by $1/2$. Positivity and \eqref{eq:middle} prove both versions of \eqref{eq:loglower}.

\subsection{Signed exterior interpolation}
Now let $M\ge2$, $d_0=\min(n,M-1)$ and $N=n+3$. Use $N$ alternating core intervals ending positive and $M-1$ exterior points. Fix $0<\beta<\min(1,1/T^2)$ and distinct increasing positive rational squares $\alpha_i$ with $\alpha_{d_0}=1$. For $0<a<\beta$ with rational square root put
\[
 z_i=a\alpha_i,\qquad v_i=\prod_{j\ne i}\frac{\beta-z_j}{z_i-z_j},
 \qquad b_j=\sum_{i=1}^{d_0}v_i z_i^j.
\]
The $d_0$ principal exterior radii are $\sqrt{z_i}$ with signs $\sgn v_i$ and baseline masses $\eta\abs{v_i}/\sqrt{z_i}$. The largest is positive. Any remaining exterior points are positive with distinct rational radii below $\sqrt{z_1}$ and above the core, and baseline masses $\eta^2$.

The quantity $b_j$ is the interpolant of $z^j$ at $\beta$. It equals $\beta^j$ for $j<d_0$. For all $j\ge0$,
\begin{equation}\label{eq:b}
 a^j\le b_j\le\beta^j,\quad b_{j+1}\le\beta b_j,\qquad
 b_j\asymp a^{j-d_0+1}\quad\text{for each fixed }j\ge d_0-1 .
\end{equation}
Indeed a monomial divided difference of order $h$ is the complete homogeneous polynomial of degree $j-h$ in its arguments, taken as zero for negative degree. This follows by induction from the difference recursion. Start the Newton expansion at the largest node. Each term is nonnegative, proving the lower bound. Its final term has the stated order and all earlier ones are smaller as $a\to0$ for fixed $j\ge d_0-1$. The interpolation error is $\prod_i(\beta-z_i)$ times the complete homogeneous polynomial of degree $j-d_0$ in the nodes and $\beta$. Increasing the degree multiplies this error by at least $\beta$, proving the ratio bound.

\head{Uniform control of signed coefficients}
Let $s$ denote the final common scale. Remove $s^{2j+1}$ from the actual moment $\sum p_i s_i R_i^{2j+1}e^{-t^2R_i^2/2}$ to obtain $\mathcal C_j$. Write $\mathcal C_j^0$ for the principal baseline contribution. For every $j\ge0$,
\begin{align}
 \eta(1-T^2\beta/2)b_j
 &\le \mathcal C_j^0
 =\eta\sum_{h\ge0}\frac{(-s^2 t^2/2)^h}{h!} b_{j+h}
 \le\eta b_j,\nonumber\\
 \abs{\mathcal C_j-\mathcal C_j^0}
 &\le C_\eps(\eta^2\sqrt a+\ell_0)a^j.\label{eq:signed}
\end{align}
The first line is the alternating-series bound from \eqref{eq:b}. For the second, the extra positive exterior points have radius at most $\sqrt a$. The exterior mass corrections from \eqref{eq:external} are $O_\eps(\ell_0)$ and the core radii are $O_\eps(\ell_0)$, all at most $\sqrt a$ for sufficiently large $b$. Here $a$ will be fixed as a function of $\eps$. Since $b_j\ge a^j$, one bit-depth threshold at fixed $\eps$ gives
\begin{equation}\label{eq:allj}
 \eta b_j/4\le\mathcal C_j\le2\eta b_j\qquad\text{simultaneously for all }j\ge0 .
\end{equation}
This matters because $\sum\abs{v_i}$ may grow without bound as $a\downarrow0$. The upper estimate $b_j\le\beta^j$ gives a uniform bound $C\eta t\abs y e^{C t\abs y}$ for the numerator. Its first term gives a lower bound $c\eta t y$ for $y>0$. Integrating and using the uniform relative-density lower bound, Jensen's inequality and the bounded extra amplitudes $s$ proves both \eqref{eq:bayes} and \eqref{eq:scales} with constants independent of $\eps$.

\subsection{Solving for all roots at once}
\begingroup\addtolength{\abovedisplayskip}{-3pt}\addtolength{\belowdisplayskip}{-3pt}Let $\He_j$ be the probabilists' Hermite polynomials, with generating function $\exp(ty-t^2/2)$. Write
\[
 J_j(S)=\int_0^1 S(u)\frac{\He_{2j+1}(\zeta(u))}{(2j+1)!}\dd u,\qquad
 f(x,S)=\sum_{j\ge0}b_j x^j J_j(S).
\]
The second expression is the limiting first-axis correlation divided by $\eta t$, by taking the odd part of the generating function at each principal exterior radius. On any fixed complex disk the integrated series is absolutely convergent by a bound $C e^{C\zeta}$. For a monic target $P$ write $f=R+P Q$ with $\deg R<n$ and analytic quotient. Such division, including multiplicities, follows from
\[
 Q(x)=\frac{1}{2\pi\ii}\oint_\Gamma \frac{f(w)}{P(w)(w-x)}\dd w,\qquad
 R(x)=\frac{1}{2\pi\ii}\oint_\Gamma \frac{f(w)(P(w)-P(x))}{P(w)(w-x)}\dd w ,
\]
on a positively oriented contour enclosing the window in the analytic domain. The second integrand uses a polynomial divided difference. The formulas are analytic in the target coefficients on a neighborhood of the compact target set.

Uniformly on the closed window and for all targets,
\begin{equation}\label{eq:division}
 \frac{[x^j]R}{b_j}=J_j+O(a)\quad(0\le j<n),\qquad
 Q/b_n=J_n+O(a).
\end{equation}
On a fixed circle outside the window the operators above have uniformly bounded norms. For $h\ge n$, $j<n$, \eqref{eq:b} gives $b_h/b_j\le C a\beta^{h-n}$. For $h\ge n+1$, $b_h/b_n\le C a\beta^{h-n-1}$. Insert these bounds into the absolutely convergent series, separating terms up to degree $n$. A first derivative with respect to a cut with quantile $y$ has error at most $C a e^{C y}$. At $a=0$ the limiting equations for balance and the first $n$ scaled rows are equivalent by triangular transformation to orthogonality to $1,\zeta,\zeta^3,\ldots,\zeta^{2n-1}$.

\head{Positive intervals at both ends}
Let $m=n+1$ and take the orthogonal cut vector $V$ of Appendix~\ref{app:centers}. The two complete core cut vectors $(0,V)$ and $(V,1)$ give complementary steps with $J_n$ strictly positive and strictly negative, respectively. Lemma~\ref{lem:entry} gives increasing positive ratios $C_i$ such that $L=\sum s_i C_i p_i$ has the same value there. While the limiting orthogonality rows are held fixed, the two inward derivatives of $L$ are nonzero in the coordinates
\begin{equation}\label{eq:coords}
 \theta_+=p_1,\qquad
 \theta_-=\int_{1-p_N}^1\frac{\zeta(u)^{2n-1}}{(2n-1)!}\dd u .
\end{equation}
The unsigned integral defining $\theta_-$ has derivative one with respect to that coordinate. With the interior cuts fixed, the highest normalized signed power row has derivative two, and the derivatives of the lower rows tend to zero.
\par\endgroup
Start with $\theta_+=\theta_-=\eps$. Solve the limiting rows for the interior cuts by their invertible Jacobian. Each moves by $O(\eps)$. Change $C_N$ by $O(\eps)$ to equalize $L$ again, possible because the last mass difference has a nonzero limit. Fix this common value. The full Jacobian of the limiting system including $L$ is uniformly invertible, by the two nonzero derivatives. In the balls of radius $\eps/2$ about these two points the rightmost quantile is $O(\sqrt{\log(1/\eps)})$, by Gaussian tails in \eqref{eq:coords}. Choose $c_*>0$ small and $a\in[c_*\eps,2c_*\eps]$ with rational square root. The derivative error in \eqref{eq:division} is at most $C a e^{C\sqrt{\log(1/\eps)}}=o(1)$ there. The center residual is $O(a)$. Preconditioning by the inverse limiting Jacobian gives a fixed-point map with derivative norm at most $1/2$ and center displacement at most $\eps/4$, with strict slack by reducing $c_*$. Thus each branch has a unique nearby positive solution. The signed quotient has size comparable to $b_n$.

\subsection{The finite exterior cuts}
Use \eqref{eq:external} with $m_o=M-1$ and \eqref{eq:remaining} with just the row $L$. Take one donor of each sign, for instance the second and third core intervals. Approximate core ratios by rationals and apply Appendix~\ref{app:integer}. For fixed $\eps$, the first derivatives of all mass corrections are $O_\eps(D^{-1})$. At compact interior cuts the argument of \eqref{eq:limit} works for any fixed number of $x$ derivatives and one parameter derivative.

There can now be further sign changes between the core and the exterior points or among the exterior points. Their tail masses $w$ lie between $c_\eps\eta^2$ and $C_\eps\eta$, with first parameter derivatives $O_\eps(D^{-1})$. Their folded quantiles $y$ tend uniformly to infinity. The folded density is at least $c\phi(y)$ and $w\le C e^{C y}\phi(y)$. Fixed-order $x$ derivatives and one parameter derivative of a folded tail, including mixed derivatives, are bounded by $C_\eps e^{C y}\phi(y)$. These estimates follow by differentiating the paired Gaussian translations on a fixed complex $x$ disk using evenness, or by Cauchy estimates there. They hold also for the signed tail divided by $\eta t$, since the exterior weights divided by $\eta$ are bounded at fixed $\eps$ and the core contributes a radius factor $O_\eps(\ell_0/\eta)$. The corresponding bounds with finitely many $y$ derivatives absorb polynomial factors into the exponential.

Implicit differentiation of each quantile, using $\abs{\partial w}\le C_\eps w$, gives bounds $C_\eps e^{C y}$ for the required derivatives of $y$ by induction. The normalized signed tail at the moving quantile therefore contributes $O_\eps(e^{C y}\phi(y))=o(1)$ with these derivatives. Equivalently, replace each tail primitive in \eqref{eq:primitive} by its infinite-endpoint value, with vanishing errors. The resulting terms telescope to the limiting core formula.

Convergence through $n$ real derivatives in $x$, also after one parameter derivative, controls the remainder and quotient uniformly even at repeated nodes. Indeed the Newton remainder uses divided differences through order $n-1$, and the quotient at $x$ uses the order-$n$ difference with $x$ appended. Their simplex integral representations give uniform bounds by the corresponding derivative norms \cite{deboor}. At each finite batch the actual functions are analytic near the real window, so the contour formulas on a sufficiently narrow neighborhood also give analyticity in coefficients. The strict contraction margins persist after rational approximation and for all sufficiently large $b$. Uniqueness joins the local analytic branches on a neighborhood of the compact target set.

Both end lengths and all internal cut motions are $O(\eps)$. At fixed $\eps$ the total exterior mass and the folded CDF discrepancies are $O_\eps(\eta)$ and can be made smaller than $\eps$. Transporting cuts under either observation law gives
\[
 \limsup_b\delta_b\le C\eps,\qquad
 c\eps^{\,n-d_0+1}\le\sigma V_p(x)\le C\eps^{\,n-d_0+1}.
\]
Taking $\eps=A\nu^{1/(n-d_0+1)}$ for sufficiently large fixed $A$ proves \eqref{eq:multiupper}. Together with Section~\ref{sec:construct}, it establishes the minimum upper count for $M\ge2$, $n\ge1$ and the varying-family claim of Theorem~\ref{thm:gap}. The multi-node argument gives no equality of the two orders in Theorem~\ref{thm:multi}.

\section{Two certified finite batches}\label{sec:finite}
Both examples have $b=32$ and $k=n=T=1$. Each batch has a fixed support and moments for the entire target interval $0\le z\le1$. We give enclosures for the infimum over the same target in both orientations, all $0<t\le1$ and both observation laws.
\begin{align}
 0.969058384741021&<d_b<0.969058384741118 &&(M=2),\nonumber\\
 0.96051766092611778&<d_b<0.96051766092611782 &&(M=3).\label{eq:cert}
\end{align}
Table~\ref{tab:strength} reports the signal strengths that accompany these bounds. The batches use different moment orders and parameters. Neither example estimates the leading constant of an asymptotic bound.
\begin{table}[htbp]
\centering\small
\caption{Simultaneous lower bounds. Multiply the last two columns by $t\abs{t^2-z}$ and $\abs{t^2-z}$, respectively. At a prescribed positive root both source advantages are exactly zero.}\label{tab:strength}
\begin{tabular}{@{}cccccc@{}}
\toprule
$M$ & $K$ & Images & $\sigma V$ & Coefficient for $\abs A$ & Coefficient for $\abs A/A_\star$\\
\midrule
2 & 5 & 10 & $9.2\times10^{-5}$ & $5.7\times10^{-8}$ & $0.00130$\\
3 & 6 & 12 & $0.00291$ & $1.79\times10^{-6}$ & $0.00373$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Rational inputs and integer sources}
For $D=2^{32}-1$ use $s_i=\sgn Z_i$ and $R_i=8\abs{Z_i}/D$ with
\begin{align*}
 Z^{(2)}&=(-1000,2000,-3000,5253,48318382),\\
 Z^{(3)}&=(3723,-5000,5306,-5613,10000,91268055).
\end{align*}
For the signed projection $z'=\pm Z_i$, form the integer images of Figure~\ref{fig:templates} as in Appendix~\ref{app:integer}. At frame $j$ the two gate values are $(D+1)/2\pm(z'-Z_j)$. Use background pairs $\lfloor D/5\rfloor\pm(z'+Z_j)$ and $(64-4K)/2$ pairs $\lfloor D/5\rfloor\pm z'$. The image vector is $a+z'v$, with $a^\top v=0$ and $v^\top v=64$. The verification reads all 22 unsigned TIFF files, checks the affine representation, counts components and computes the Euler characteristic of the foreground square complex. The integer threshold margin is at least $1/2$ before division by $D$.
\begin{figure}[tbp]
\centering
\newcommand{\patternrow}[3]{\begin{tikzpicture}[x=1mm,y=1mm,baseline=.8mm]
\fill[#3] (0,0) rectangle (#2,1);
\foreach \shape [count=\i from 0] in {#1}{
 \begin{scope}[shift={({6*\i},0)}]
 \fill[#3] (0,1) rectangle (1,4) (3,1) rectangle (4,4);
 \def\firstgate{L}\def\secondgate{R}
 \ifx\shape\secondgate\else\fill[#3] (1,3) rectangle (2,4);\fi
 \ifx\shape\firstgate\else\fill[#3] (2,3) rectangle (3,4);\fi
 \end{scope}}
\end{tikzpicture}}
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.55}
\begin{tabular}{@{}ccccc@{}}
\toprule
&\multicolumn{2}{c}{$M=2$, $30\times9$}&\multicolumn{2}{c}{$M=3$, $36\times9$}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
$i$ & One hole & Open & One hole & Open\\
\midrule
1 & \patternrow{B,R,L,R,R}{28}{lake} & \patternrow{L,R,L,R,R}{28}{ink} & \patternrow{B,L,R,L,R,R}{34}{lake} & \patternrow{R,L,R,L,R,R}{34}{ink}\\
2 & \patternrow{L,B,L,R,R}{28}{lake} & \patternrow{R,R,L,R,R}{28}{ink} & \patternrow{R,B,R,L,R,R}{34}{lake} & \patternrow{L,L,R,L,R,R}{34}{ink}\\
3 & \patternrow{R,R,B,R,R}{28}{lake} & \patternrow{L,L,L,R,R}{28}{ink} & \patternrow{L,L,B,L,R,R}{34}{lake} & \patternrow{R,R,R,L,R,R}{34}{ink}\\
4 & \patternrow{L,L,L,B,R}{28}{lake} & \patternrow{R,R,R,R,R}{28}{ink} & \patternrow{R,R,R,B,R,R}{34}{lake} & \patternrow{L,L,L,L,R,R}{34}{ink}\\
5 & \patternrow{L,L,L,L,B}{28}{lake} & \patternrow{R,R,R,R,R}{28}{ink} & \patternrow{L,L,L,L,B,R}{34}{lake} & \patternrow{R,R,R,R,R,R}{34}{ink}\\
6 &  &  & \patternrow{L,L,L,L,L,B}{34}{lake} & \patternrow{R,R,R,R,R,R}{34}{ink}\\
\bottomrule
\end{tabular}
\caption{Thresholded foregrounds of all 22 unsigned integer images. Row $i$ uses projections $Z_i$ and $-Z_i$ for the two labels in each batch. The diagrams show the four active rows. All remaining rows are below threshold. A gray-level rendering would conceal the small gate offsets.}\label{fig:templates}
\end{figure}
Set $p(\theta)=p^0+\theta h$. Divide the following vectors by $10^9$ and append a zero.
\begin{align*}
 v^{(2)}&=(2000000,310989148,498000000,189010852),\\
 v^{(3)}&=(305263555,490000000,114736445,10000000,80000000).
\end{align*}
Transfer mass from the penultimate position to the last so that $\sum p_i^0 Z_i=m_0$. Both positions have positive sign. Require $h$ to annihilate mass, balance and signed powers through order $M$, with its first coordinate fixed by Table~\ref{tab:inputs}. The rational solution is unique by direct elimination. The table gives two closed parameter intervals for each batch.
\begin{table}[htbp]
\centering\small
\caption{Exact parameter intervals. The multipliers in the headings apply to both endpoints.}\label{tab:inputs}
\begin{tabular}{@{}ccrrr@{}}
\toprule
$M$ & $m_0$ & $10^6 h_1$ & $10^6\theta_+$ & $10^6\theta_-$\\
\midrule
2 & 29528 & $-306196$ & $[-12950,20]$ & $[-999320,-992400]$\\
3 & 322123 & $295264$ & $[-20,12250]$ & $[-1000800,-990600]$\\
\bottomrule
\end{tabular}
\end{table}

For $m=m_1=8m_0/D$ the minimum masses exceed $0.000608,0.000231,0.003529,0.000946$ in row order, positive branch first. Exact endpoint tests suffice for these affine quantities and for
\[
 p_KR_K(1-R_K^2/2)-\sum_{s_i=-1}p_i R_i>0.9m,\qquad
 \sum_i p_i R_i<1.2m,\qquad R_K<0.2 .
\]
The first inequality gives all positive odd tilted moments since $R_K$ is largest. Moreover
\begin{equation}\label{eq:fscale}
 0.78mt\le A_\star\le0.80mt,\qquad A_\star^2\le A_{\mathrm S}\le1.03(mt)^2.
\end{equation}
For the first pair use $a_0(u-u^3/6)\le d(u)\le a_0u$ at $u\ge0$, bounding the negative-group cubic error by $R_{K-1}^3$ for the upper estimate. For the second pair use Jensen's inequality and $D_p\ge e^{-0.02}>0.98$. The squared Gaussian norm of $N_p$ equals $\sum_{j\ge0}m_{2j+1}^2t^{4j+2}/(2j+1)!$ by Hermite orthogonality, with $\abs{m_{2j+1}}<1.2m/25^j$ for $j\ge1$.

\subsection{Certified derivatives on closed rectangles}
Write $x=t^2$, $B_0=A/(mt)$, $D_y=d'(y)$, $H_i=\He_i(y)/i!$, $M_0=1$, $M_{2j}=m_{2j}$ for $j\ge1$ and $M_{2j+1}=m_{2j+1}/m$ for $j\ge0$. Use the four series
\begin{align*}
 H&=\sum_{j\ge0} M_{2j}x^j H_{2j},&
 L&=\sum_{j\ge0} M_{2j+1}x^j H_{2j+1},\\
 O&=\sum_{j\ge1} M_{2j}x^j H_{2j-1}/(2j),&
 W&=\sum_{j\ge0} M_{2j+1}x^j H_{2j}/(2j+1).
\end{align*}
The recursion is $H_0=1$, $H_1=y$, $H_i=(yH_{i-1}-H_{i-2})/i$. Integration of the Hermite series gives $F=d-D_y O$, $F_y=D_y H$, and normalized signed tail $D_y W$ with $y$ derivative $-D_y L$. Only $K-2$ cuts $y_i=F^{-1}(P_i)$ change sign. Therefore
\[
 B_0=s_1 d'(0) W(x,0)-2\sum_{i=1}^{K-2}s_i d'(y_i)W(x,y_i).
\]
For $v=x,\theta$ each cut contributes the following to $\partial_v B_0$, in addition to the derivative of the first term.
\[
 2s_i\left[-D_y\partial_v W+(L/H)(\partial_v P_i+D_y\partial_v O)\right]_{y=y_i}.
\]
The partial derivatives inside the brackets hold $y$ fixed.

The translation formula and $\sup\abs{\Phi''}<1/4$ give $0\le d-F\le m_2/4$ and $\zeta(P_i)\le y_i\le\zeta(P_i+m_2/4)$. Divide every parameter interval into eight equal closed cells, keeping $x\in[0,1]$ throughout. Enclosed quantiles are below $4.3$. The unit-circle Cauchy bound gives $\abs{H_i}\le e^5<150$ there. Absolute moment bounds for the masses and their parameter derivatives are at most $4/25^j$ in either parity after normalization. Truncation through $j=13$ thus costs at most $600\sum_{j\ge14}j/25^j<10^{-12}$ in each series and needed partial derivative. Outward rounding and implicit differentiation give Table~\ref{tab:derivative}. A separate check using real ball arithmetic \cite{arb} differentiates the implicit cuts in $t$ through order twelve, with adaptive subdivision in $\theta$. Both checks verify the stated inequalities.

\begin{table}[htbp]
\centering\small
\caption{Derivative enclosures for $B_0$. The last column gives the signs for all $x$ at the left and right endpoints of each parameter interval.}\label{tab:derivative}
\begin{tabular}{@{}ccccc@{}}
\toprule
$M$ & $\sigma$ & $1000\,\partial_x B_0$ & $\partial_\theta B_0$ & Endpoint signs\\
\midrule
2 & $+$ & $[1.219,1.247]$ & $[0.093,0.100]$ & $-,+$\\
2 & $-$ & $[-1.162,-1.053]$ & $[0.116,0.230]$ & $-,+$\\
3 & $+$ & $[4.094,4.376]$ & $[-0.368,-0.342]$ & $+,-$\\
3 & $-$ & $[-3.348,-2.994]$ & $[0.313,0.344]$ & $-,+$\\
\bottomrule
\end{tabular}
\end{table}
The endpoint signs follow by adjoining the endpoint $x$ derivative enclosures to $B_0(0,\theta)=I_0(\theta)$. Each equation $B_0(z,\theta)=0$ therefore has a unique analytic selection $\theta_\sigma(z)$ on a neighborhood of $[0,1]$. The $x$ derivative bounds, integrated from $z$, imply Table~\ref{tab:strength} by \eqref{eq:fscale}. At $x=0$ the normalized functions and their derivatives use continuous values. In particular an error of order $x$ that vanishes at the origin satisfies a non-strict bound there.

\subsection{The infimum for a common target}
Let $v_i,w_i$ be the changing cuts on each branch in its own rank, and write $H_i'=\sum_{j\le i}h_j$ for the slopes of the cuts. The orders at a common target are
\begin{align*}
 M=2:\quad &v_1<w_1<v_2<w_2<v_3<w_3,\\
 M=3:\quad &w_1<v_1<w_2<v_2<w_3<v_3<v_4<w_4 .
\end{align*}
All adjacent comparisons hold on the product of the two parameter intervals by affine endpoint tests except $v_2<w_3$ for $M=3$. For this pair,
\[
 \theta_+'(z)\ge0.004094/0.368>0.003348/0.313\ge\theta_-'(z)>0,\quad
 H_2'>H_3'>0.
\]
Thus $w_3-v_2$ decreases and its value at $z=1$ exceeds $0.000815$ by direct bracketing of the two roots. In either order the alternating sum of cut distances gives exactly
\begin{equation}\label{eq:exactD}
 D_0(z)=2\abs{H_2'}(\theta_+(z)-\theta_-(z))
\end{equation}
for disagreement in the common uniform rank. This identity follows by collecting the affine terms and using balance. For $M=2$, $\theta_+'<0<\theta_-'$. For $M=3$ the preceding derivative comparison applies. Hence $D_0$ is minimized at $z=1$ and $z=0$, respectively.

To pass to positive signals, use $F_{p,t}(y)=\sum p_i(d(y-tR_i)+d(y+tR_i))/2$. The second moments agree, and $\norm{d^{(4)}}_\infty<4$ follows from $d^{(4)}(y)=a_0(3y-y^3)e^{-y^2/2}$. Only the other branch's cuts must be moved under either observation law. Consequently
\[
 \min_z D_0(z)-\Delta_*\le d_b\le\min_z D_0(z),\qquad
 \Delta_*=\frac{K-2}{6}\max_{\theta_+,\theta_-}\abs{\theta_+-\theta_-}
         \sum_i\abs{h_i}R_i^4 .
\]
The upper bound follows by taking $t\downarrow0$ at the minimizing target. The two allowances are below $9.679\times10^{-14}$ and $3.332\times10^{-17}$. At the endpoint targets we bracket the branch parameters with rational intervals of width $2\times10^{-24}$ using strict endpoint signs in \eqref{eq:primitive} or $I_0$. Substitution in \eqref{eq:exactD} proves \eqref{eq:cert}.

\subsection{Source accuracy at a fixed selection}
At $z=1/4$ the correlation is exactly zero for both branches at $t=1/2$. Hold those selected probabilities fixed and evaluate at $t=1$. For a positive source radius $R_i$ and an absolute interval $(a,b)$, the positive and negative observation probabilities are respectively $\Phi(b-tR_i)-\Phi(a-tR_i)$ and $\Phi(b+tR_i)-\Phi(a+tR_i)$. Subtract them and multiply by $s_i$ and the interval's terminal sign. The negative source gives the same contribution by reflection. Direct interval integration with bracketed quantiles gives Table~\ref{tab:accuracy} and Figure~\ref{fig:ranks} independently of the Hermite truncation.
\begin{table}[htbp]
\centering\small
\caption{Common target $z=1/4$ at $t=1$. The disagreement probabilities are evaluated separately under each observation law and agree to the digits displayed. Each accuracy is measured under its own source law. Values are rounded.}\label{tab:accuracy}
\begin{tabular}{@{}ccrrr@{}}
\toprule
$M$ & Law & Disagreement & $A(1)$ & Source accuracy\\
\midrule
2 & $+$ & $98.372729\%$ & $5.09235\times10^{-8}$ & $50.00000255\%$\\
2 & $-$ & $98.372729\%$ & $-4.66333\times10^{-8}$ & $49.99999767\%$\\
3 & $+$ & $96.102725\%$ & $1.89660\times10^{-6}$ & $50.00009483\%$\\
3 & $-$ & $96.102725\%$ & $-1.43843\times10^{-6}$ & $49.99992808\%$\\
\bottomrule
\end{tabular}
\end{table}
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=123mm,y=4.5mm,font=\small\sffamily]
\fill[lake] (0,10) rectangle (.027,10.58);
\node[anchor=west] at (.035,10.28) {$S=+1$};
\fill[amber] (.245,10) rectangle (.272,10.58);
\node[anchor=west] at (.28,10.28) {$S=-1$};
\fill[ink] (.49,10) rectangle (.517,10.58);
\node[anchor=west] at (.525,10.28) {Agreement};
\foreach \x in {0,.25,.5,.75,1}{
 \draw[mist,line width=.5pt] (\x,.05)--(\x,8.08);
 \node[below,text=slate,font=\footnotesize\sffamily] at (\x,0) {\x};}
\begin{scope}[yshift=23.40mm]
\node[anchor=west,inner sep=0pt,text=ink] at (0,3.57) {\bfseries $M=2$};
\node[anchor=east,inner sep=0pt,text=slate] at (1,3.57) {Agreement 1.6273\%};
\node[anchor=east] at (-.01,2.35) {$p_+$};
\fill[amber] (0,2) rectangle (.002972018316,2.7);
\fill[lake] (.002972018316,2) rectangle (.314558918976,2.7);
\fill[amber] (.314558918976,2) rectangle (.811586900660,2.7);
\fill[lake] (.811586900660,2) rectangle (1,2.7);
\node[anchor=east] at (-.01,1.35) {$p_-$};
\fill[amber] (0,1) rectangle (.307539040051,1.7);
\fill[lake] (.307539040051,1) rectangle (.806422562979,1.7);
\fill[amber] (.806422562979,1) rectangle (.998883522927,1.7);
\fill[lake] (.998883522927,1) rectangle (1,1.7);
\node[anchor=east,font=\footnotesize\sffamily] at (-.01,.34) {Same};
\fill[mist] (0,0) rectangle (1,.68);
\fill[ink] (0,0) rectangle (.002972018316,.68);
\fill[ink] (.307539040051,0) rectangle (.314558918976,.68);
\fill[ink] (.806422562979,0) rectangle (.811586900660,.68);
\fill[ink] (.998883522927,0) rectangle (1,.68);
\end{scope}
\begin{scope}[yshift=0.90mm]
\node[anchor=west,inner sep=0pt,text=ink] at (0,3.57) {\bfseries $M=3$};
\node[anchor=east,inner sep=0pt,text=slate] at (1,3.57) {Agreement 3.8973\%};
\node[anchor=east] at (-.01,2.35) {$p_+$};
\fill[lake] (0,2) rectangle (.306150919019,2.7);
\fill[amber] (.306150919019,2) rectangle (.796705778919,2.7);
\fill[lake] (.796705778919,2) rectangle (.910328066517,2.7);
\fill[amber] (.910328066517,2) rectangle (.919773206617,2.7);
\fill[lake] (.919773206617,2) rectangle (1,2.7);
\node[anchor=east] at (-.01,1.35) {$p_-$};
\fill[lake] (0,1) rectangle (.010502998111,1.7);
\fill[amber] (.010502998111,1) rectangle (.316192151992,1.7);
\fill[lake] (.316192151992,1) rectangle (.801024351636,1.7);
\fill[amber] (.801024351636,1) rectangle (.995335197755,1.7);
\fill[lake] (.995335197755,1) rectangle (1,1.7);
\node[anchor=east,font=\footnotesize\sffamily] at (-.01,.34) {Same};
\fill[mist] (0,0) rectangle (1,.68);
\fill[ink] (0,0) rectangle (.010502998111,.68);
\fill[ink] (.306150919019,0) rectangle (.316192151992,.68);
\fill[ink] (.796705778919,0) rectangle (.801024351636,.68);
\fill[ink] (.910328066517,0) rectangle (.919773206617,.68);
\fill[ink] (.995335197755,0) rectangle (1,.68);
\end{scope}
\node[text=slate,font=\footnotesize\sffamily] at (.5,-1.55) {Folded rank under the positive-orientation observation law};
\end{tikzpicture}
\caption{Both rules on the same observation at $z=1/4$, $t=1$. The two sign rows omit the common Bayes factor. The dark intervals in the third row are the agreement set. The horizontal axis uses the positive-orientation law in each batch.}\label{fig:ranks}
\end{figure}

\clearpage
\section{Interpretation and scope}\label{sec:end}
The comparison concerns how two exact deterministic rules partition one observation space. The underlying prior, conditional on the label, is constrained by a finite list of moments. Strong disagreement can coexist with small source correlations because interval length and posterior-weighted label correlation measure different quantities. The prescribed positive root is the clearest case. Each rule has source accuracy exactly $1/2$ there, even if the two rules disagree on most observations.

A useful comparison holds under a single observation law. For $\pi\in\{p,q\}$, let $C_{\pi,r}(t)=\E_\pi[LJ_{r,t}(Z_t)]$ for $r=p,q$. Since the labels are binary,
\[
 \begin{aligned}
 C_{\pi,p}(t)+C_{\pi,q}(t)
 &=2\E_\pi\!\left[U_\pi(Z_t)J_{p,t}(Z_t)
                  \ind{J_{p,t}(Z_t)=J_{q,t}(Z_t)}\right],\\
 \abs{C_{\pi,p}(t)+C_{\pi,q}(t)}
 &\le 2\sqrt{A_{\mathrm S,\pi}(t)\{1-\Dscr_\pi(p,q;t)\}} .
 \end{aligned}
\]
The identity follows by conditioning on $Z_t$ and the inequality by Cauchy--Schwarz. Thus high disagreement constrains the sum of the correlations under one law. It leaves room for cancellation. The quantities $A_p$ and $A_q$ instead use different laws. Their values in Table~\ref{tab:accuracy} come from separate integrations.

\head{Quantifiers and limitations}
The three one-node orders describe the sequence $K=M+3$ under the full set of mirror, balance, scale and selection assumptions. The lower estimates apply to every fixed feasible choice of scale bounds. The constructions first fix sufficiently wide bounds, choose a margin $\nu$ and a family, and then let the bit depth increase. A different family can be chosen at a smaller margin. The estimates leave open the best constants, the effect of an extra radius at fixed $M$, and the gap between the several-node exponents.

\head{Model scope}
The calculations apply to finite known priors, exact conditional means and exact flow endpoints. Their scope excludes training, numerical solver errors and the performance of learned diffusion systems.

\head{Assistance and review status}
ChatGPT and Codex assisted with the mathematical analysis, development and checking of proofs, numerical and symbolic computations, programming, writing and editing. The AI-assisted checks were internal. The author checked and understood the overview and the statements of the main results. The author has not verified all the proofs.

\head{Computational materials}
Appendix~\ref{app:arithmetic} describes the arithmetic checks. The TIFF files, trial vectors, verification programs and run transcripts are not included with this article. The rights notice on the first page also applies to those materials.

\clearpage
\appendix
\section{Integer realization and the empty prescription}\label{app:integer}
\subsection{Orthogonal projection with a topological label}
Let $X_0$ be an unscaled vector with first coordinate in $[-1,1]$ at distinct signed radii and the other coordinates equal to independent fair signs. Assume $Q_0X_0$ has integer coordinates and $s=L_0 Q_0/D\le1$, $s\to1$. Write
\[
 H_0=2^{k-1}K,\qquad w=(1,3,\ldots,3^{k-1}).
\]
Choose a fixed even integer $L_0\ge32\norm w_1$ with $L_0^2>4H_0\norm w_2^2$. The values $w^\top X_0$ are distinct. Indeed a change in the highest differing sign dominates the sum of all possible lower-coordinate changes. For Sections~\ref{sec:construct} and \ref{sec:multi}, clear the denominators of all exterior radii and core ratios by $L_d$ and set
\[
 Q=\lfloor D/(L_0 L_d)\rfloor,\qquad Q_0=L_d Q,\qquad\ell_0=1/Q.
\]

Place one four-by-four square frame per positive-label projection $z$, with two columns between successive frames and a shared continuous bottom bar. Use intensity one on the frame and zero inside. Replace the two middle top cells by
\[
 (D+1)/(2D)\ \pm\ (Q_0/D)(w^\top X_0-z).
\]
Both are above threshold exactly when $w^\top X_0=z$. Otherwise exactly one is below threshold, since the scaled difference is a nonzero integer. The foreground stays connected by the bar. Each open frame connects its interior to the unbounded complement through a missing cell. A closed frame creates exactly one bounded component. All coordinates are multiples of $1/D$ with the claimed threshold margin.

Set $a=\lfloor D/5\rfloor/D$. For each frame add one background pair $a\pm(Q_0/D)(w^\top X_0+z)$ and, for every $i<j$, two pairs
$a\pm(Q_0/D)(w_i X_{0,j}-w_j X_{0,i})$.
For each coordinate $i$ add $(L_0^2-4H_0\norm w_2^2)/2$ further pairs $a\pm(Q_0/D)X_{0,i}$. All these offsets are at most $1/16$ in magnitude. They fit in a fixed rectangular array padded with zeros. For the matrix of integer linear coefficients $A$ before the factor $Q_0/D$, the gate and first background pairs cancel the mixed intercept contributions. The identity
\[
 (w^\top x)^2+\sum_{i<j}(w_i x_j-w_j x_i)^2=\norm w_2^2\norm x_2^2
\]
gives $A^\top A=L_0^2 I$. Thus $U=A/L_0$ satisfies $X=b_0+s U X_0$, $U^\top U=I$ and $U^\top b_0=0$. The projection recovers the desired coordinates. Both affine maps preserve the moment conditions through degree $M$.

For the particular single-axis arrays of Section~\ref{sec:finite}, the same algebra applies directly with integer linear coefficients of norm $8$. The explicit small grid offsets in those arrays keep every background pixel below threshold without the general sufficient size condition on $L_0$. In zero-based indexing the shared baseline is row $4$, columns $1,\ldots,6K-2$. Frame $i$ starts at column $1+6(i-1)$ with top row $1$. Fill the background pairs in rows $6,7$ in increasing order starting at column $1$ and wrapping after column $6K-2$. All remaining pixels are zero.

\subsection{No prescribed nodes}
Let $n=0$. Set $h=Q^{-1/3}\asymp\eta$, use three unscaled radii $h^3(1,2,3)$ of signs $(+,-,+)$, and use $M$ distinct positive rational exterior radii in $(1/2,1]$, the last one equal to one. With $\Delta=2h$ the two core cut pairs are
\[
 (\Delta,1/2+\Delta),\qquad (1/2-\Delta,1-\Delta).
\]
Give the last exterior point baseline mass $h$ and the others $h^2$. Deduct from the last core interval and use \eqref{eq:external} for all $M$ moments. Corrections are $O(h^3)$, leaving every mass positive even on the shorter last interval. The implementation above uses $L_d$ clearing the fixed exterior denominators.

Write $\tau=st$. Both folded laws are $d+O_T(h)$ uniformly. The two steps converge away from the cuts to $S_0(u)=\sgn(u-1/2)$ and its negative. Under either observation law agreement is confined to $O_T(h)$ neighborhoods of $0,1/2,1$. The two first-axis correlations divided by $h\tau$ converge uniformly to
\[
 \pm\int_0^1 S_0(u)e^{-\tau^2/2}
               \frac{\sinh(\tau\zeta(u))}{\tau}\dd u .
\]
For this assertion the core costs $O(h^2)$, the smaller exterior points cost $O(h)$, and cut movement is controlled by the integrable envelope $C(1+\zeta)e^{T\zeta}$. The kernel is strictly increasing in $u$ including at $\tau=0$, so its upper-half minus lower-half integral has a positive minimum on the compact window. The last radius dominates all negative odd tilted moments as in Section~\ref{sec:construct}, giving the common Bayes sign and both scales there. The ratio $h/\eta$ stays between positive constants. The extra axes give the factor in \eqref{eq:product}. This proves the count for $n=0$ and $\delta_b=O(\eta)$ in Theorem~\ref{thm:gap}.

\section{Orthogonal cuts and two derivative estimates}\label{app:centers}
This appendix proves the properties of the cut systems used in the constructions. The finite interval checks for small systems are described in Appendix~\ref{app:arithmetic}.

\subsection{Existence, uniqueness and interlacing}
For $m\ge2$ use $m$ cuts $0<v_1<\cdots<v_m<1$ and interval signs $e_i=(-1)^{m+1-i}$, $1\le i\le m+1$. Put $v_0=0$, $v_{m+1}=1$, $\rho_i=v_i-v_{i-1}$ and $y_i=\zeta(v_i)$ at finite interior cuts.
\begin{lemma}\label{lem:center}
There is a unique such step $S_m$ orthogonal on $(0,1)$ to
\[
 1,\ \zeta,\ \zeta^3,\ \ldots,\ \zeta^{2m-3}.
\]
Its next integral $I_{m-1}$ is positive. The cuts for consecutive $m$ strictly interlace. Omitting the last orthogonality equation gives a local analytic curve along which every cut moves strictly to the right and $I_{m-2}$ changes sign simply at the center.
\end{lemma}
\begin{proof}
Any list of increasing nonnegative powers has positive evaluation determinant on increasing positive arguments. Dividing by the lowest power and applying Rolle's theorem inductively proves nonsingularity, including the zero count with multiplicities. A geometric progression of arguments gives the sign by a Vandermonde determinant.

Approximate $\zeta^{2m-1}$ in $L^1$ by the span of the displayed functions. A minimizer exists by finite dimensionality and coercivity. The residual has at most $m$ zeros. Differentiating its norm in each admissible direction gives the sign orthogonality, since the zeros have measure zero. If the sign changed only $r<m$ times, the determinant formed from the first $r+1$ functions at these changes and one variable argument would have the same signs up to an overall factor. Its integral against the step would be nonzero. The residual is positive at the right end. Conversely, interpolate at the cuts of any orthogonal step. Its residual has exactly these simple zeros, with sign equal to the step. Testing each of two such residuals against the other sign gives opposite inequalities between their norms, so equality forces identical signs almost everywhere. The next integral equals the positive residual norm.

Both $S_m+S_{m+1}$ and $S_m-S_{m+1}$ are orthogonal to the first $m$ functions. Each is nonzero at one end and must have at least $m$ changes among its nonzero intervals by the same determinant test. Together they therefore require at least $2m+2$ intervals, the maximum allowed by the union of the cuts. There are no shared cuts. The two functions have alternating nonzero intervals and each changes sign on returning to its next one. Consecutive cuts must come from different lists.

Finally column $i$ of the first $m-1$ derivative rows is $2e_i$ times the vector of the first $m-1$ functions evaluated at $v_i$. All maximal minors are nonzero. The alternating cofactor signs cancel the signs $e_i$, giving a strictly positive null vector. The implicit function theorem gives the claimed curve, parametrized for example by $v_1$. The full Jacobian is invertible, proving the simple crossing.
\end{proof}

\subsection{Two properties of the same center}
Write $T_i=\sum_{j>i}e_j\rho_j$, $T_0=T_{m+1}=0$, $Y=1-v_{m-1}$ and $Z=1-v_m$. For $m\ge3$ let $u_i$ be the positive tangent of Lemma~\ref{lem:center}, with arbitrary common speed. Dots denote this derivative. For a list $C_1,\ldots,C_{m+1}$ with gaps $g_i=C_{i+1}-C_i$ set $L_j=\sum_i e_i\rho_i C_i^j$. In particular $L_1=T\cdot g$.
\begin{lemma}[A tangent moment]\label{lem:tangent}
Take $j=1$ for odd $m$ and $j=2$ for even $m$. Put
\[
 E=T_j,\quad r=\dot T_j/E,\quad \lambda_i=u_i/(1-v_i),\quad
 D_*=\frac{\lambda_m+r}{\lambda_{m-1}+r}.
\]
Then $E>0$ and $\lambda_{m-1}+r>0$. Starting with $C_1=0$, the gaps
\begin{equation}\label{eq:gaps}
 g_j=H=\frac{Z(D_*-1)}{E},\qquad
 g_{m-1}=l=\frac{Z D_*}{Y},\qquad g_m=1-2l
\end{equation}
are strictly positive. Set all others to zero. Then $L_1=\dot L_1=0$, with $L_2>0$ for $m\ge4$ and $L_3>0$ for $m=3$.
\end{lemma}

The formulas solve $EH-Yl+Z=0$ and $rEH+u_{m-1}l-u_m=0$ because $T_{m-1}=-Y+2Z$, $T_m=Z$. The determinant in $H,l$ is $EY(\lambda_{m-1}+r)$. Direct expansion gives
\begin{equation}\label{eq:L2}
 L_2/Z=1-2l+2l^2-(Z/Y)D_*^2-(Z/E)(D_*-1)^2 .
\end{equation}

The second property uses a different list with $N=m+2$ intervals, signs $s_i=(-1)^{N-i}$ and one additional cut. For this list let $\mathcal L=\sum s_i C_i p_i$ where $p_i$ are the interval lengths. Its cut gradient has entries $s_i(C_i+C_{i+1})$. Write $n=m-1$ and
\[
 a(y)=(1,y,y^3/3!,\ldots,y^{2n-1}/(2n-1)!)^\top,\quad
 J=[e_i a(y_i)]_{i=1}^m,\qquad
 Jw=-\mathbf e_m,\quad Ju^+=e_1\mathbf e_1 ,
\]
where $\mathbf e_i$ is a coordinate vector. The notation in $a(y)$ lists the constant and all odd degrees through $2n-1$, including only $1,y$ when $n=1$. Both $w$ and $u^+$ have positive entries by the cofactor signs. The vector $w$ is proportional to the previous tangent when $m\ge3$.
\begin{lemma}[Entering the two end faces]\label{lem:entry}
For every $m\ge2$ there exist strictly increasing positive $C_i$ such that
\[
 \mathcal L(0,V)=\mathcal L(V,1),\qquad U B<0,\quad C\ne0,\qquad V=(v_1,\ldots,v_m),
\]
where $U=D\mathcal L(1,u^+)$, $B=D\mathcal L(0,w)$ and $C=D\mathcal L(w,0)$ denote directional derivatives, with parentheses denoting concatenation. In the coordinates \eqref{eq:coords} the two inward derivatives, with the orthogonality conditions maintained, tend to $U$ and $-C$.
\end{lemma}

To see the last statement, the interior derivative matrices are $2J$ and $-2J$. The first new interval has sign $-e_1$ and $\zeta(0)=0$, giving interior derivative $u^+$. At the right end the derivative of the new interval divided by the highest power in \eqref{eq:coords} tends to $2\mathbf e_m$ in the constraint rows. This gives interior derivative $-w$, while the derivative of the last cut itself tends to zero.

With $g_i=C_{i+1}-C_i$ on the longer list, the equality is
\[
 \mathcal L(0,V)-\mathcal L(V,1)=\sum_{i=1}^{m+1}(T_{i-1}+T_i)g_i=0 .
\]
Use the following initial gaps, setting the other gaps to zero. The last two columns follow by substitution using the balance row of $J$.
\begin{center}
\small
\begin{tabular}{@{}ccccc@{}}
\toprule
$m$ & $g_1$ & Other gap & $U$ & $B$\\
\midrule
Even & $Z/v_1$ & $g_{m+1}=1$ & $Z/v_1-u_m^+$ & $-w_m$\\
Odd & $(Y-3Z)/v_1$ & $g_m=1$ & $-g_1+u_{m-1}^+-2u_m^+$ & $w_{m-1}-2w_m$\\
\bottomrule
\end{tabular}
\end{center}
Once $g_1>0$ and $UB<0$ hold, perturb all gaps to strict positivity, solving the equality for $g_1$. On this hyperplane we can also require $C\ne0$. Its coefficients at $g_{m+1}$ and $g_1$ are zero and $e_1w_1\ne0$, while the equality has nonzero last coefficient $Z$. Finally translate the list to $C_1=1$ using balance.

\subsection{Finite checks and an integral representation}
For Lemma~\ref{lem:tangent} with $3\le m\le8$ and Lemma~\ref{lem:entry} with $2\le m\le8$, the checks of Appendix~\ref{app:arithmetic} verify every required strict sign. For the rest put $z_i=y_i^2/2$. The check at $m=8$ and interlacing give, for all $m\ge8$,
\begin{equation}\label{eq:anchor}
 z_1<0.0169,\qquad z_2<0.2,\qquad z_3<1,\qquad z_{m-1}>6.5 .
\end{equation}
In the variable $z=y^2/2$, orthogonality to the odd powers is polynomial orthogonality against $e^{-z}\dd z$ through degree $m-2$. Integrating by intervals gives
\begin{equation}\label{eq:checkrows}
 1+2\sum_{i=1}^m e_i v_i=0,\qquad
 \sum_{i=1}^m e_i e^{-z_i} z_i^j =
 \begin{cases}e_1/2,&j=0,\\0,&1\le j\le m-2.\end{cases}
\end{equation}
The first row is balance. The remaining rows follow successively by integration by parts.

Put $P_+(t)=\prod_i(t+z_i)$ and $b_i=1/\prod_{h\ne i}\abs{z_i-z_h}$. Partial fractions give
\[
 \sum_i\frac{e_i b_i}{t+z_i}=\frac{e_1}{P_+(t)},\qquad
 \sum_i e_i b_i z_i^j=0\quad(0\le j\le m-2).
\]
The nullspace from the $m-2$ homogeneous exponential rows of \eqref{eq:checkrows} is spanned by $(b_i)$ and $(b_i/z_i)$. Thus for $B_*=P_+(0)/2$,
\begin{equation}\label{eq:bary}
 e^{-z_i}=b_i(A_{\rm b}+B_*/z_i).
\end{equation}
Here $A_{\rm b}$ is a local scalar. Let the probability measure $\omega$ have density proportional to $1/(\sqrt t P_+(t))$ on $(0,\infty)$ and put
\[
 h_0(t)=\tfrac12\int_0^1\frac{e^{-tu}}{\sqrt{1-u}}\dd u,\quad
 \alpha=\frac{\E_\omega[t h_0(t)]}{\E_\omega h_0(t)},\qquad
 \beta=\E_\omega t .
\]
Since $h_0$ is strictly decreasing, $0<\alpha<\beta$. For $\mathcal H(z)=e^z\erfc(\sqrt z)$ we have
\begin{equation}\label{eq:Htail}
 \mathcal H(z)=\frac1{\sqrt\pi}\int_0^\infty\frac{e^{-v}}{\sqrt{z+v}}\dd v
 =\frac2{\pi\sqrt\pi}\int_0^\infty \frac{\sqrt t\,h_0(t)}{z+t}\dd t .
\end{equation}
The second formula uses $w^{-1/2}=\pi^{-1}\int_0^\infty t^{-1/2}/(w+t)\dd t$ and then the sum and ratio of the integration variables. Balance says $\sum e_i e^{-z_i}\mathcal H(z_i)=e_1/2$. Substitute \eqref{eq:bary} and use
\[
 \sum_i\frac{e_i b_i}{z_i(t+z_i)}
 =\frac{e_1}{t}\left(\frac1{P_+(0)}-\frac1{P_+(t)}\right).
\]
The constant term cancels the right side by $\mathcal H(0)=1$. What remains is $A_{\rm b}\E_\omega[t h_0]=B_*\E_\omega h_0$, so $A_{\rm b}=B_*/\alpha$.

The vector with entries $b_i(z_i+\beta)/\sqrt{z_i}$ meets the tangent odd equations by the partial fractions. Its balance equation reduces by the same integral identity to $\int_0^\infty(\beta-t)/(\sqrt t P_+(t))\dd t=0$. Hence we may normalize the tangent as
\begin{equation}\label{eq:speed}
 u_i=\frac2{\sqrt\pi}\sqrt{z_i}\,e^{-z_i}\frac{z_i+\beta}{z_i+\alpha}.
\end{equation}
Set $a=\sqrt{z_1}$, $b=\sqrt{z_2}$ and $c=\sqrt{z_3}$. Dropping all but the first three factors of $P_+$ increases expectations of increasing functions, by removal of a decreasing density weight. Partial fractions in the remaining three factors, integrating $t^{-1/2}/(t+z_i)$, give
\begin{equation}\label{eq:twomeans}
 \beta\le\frac{abc}{a+b+c}<ab,\qquad
 \E_\omega t^2\le\frac{abc(ab+bc+ca)}{a+b+c}\le abc(a+b).
\end{equation}

\subsection{The early cuts}
At the first cut \eqref{eq:bary} implies
\begin{equation}\label{eq:z1}
 1+z_1/\alpha=2e^{-z_1}\prod_{i>1}(1-z_1/z_i).
\end{equation}
In particular $\alpha>z_1$. Let $\kappa=z_1(1+\sum_{i>1}1/z_i)$. If $\kappa\le1/16$, the product lower bound gives $z_1/\alpha\ge1-2\kappa\ge7/8$. In the defining ratio for $\alpha$ substitute $t=z_1 u$, use $h_0(t)\ge e^{-t}$ in the numerator and bound the denominator integral by $\pi$ after canceling common factors. This yields
\[
 \alpha/z_1\ge\frac1\pi\int_0^\infty\frac{\sqrt u}{1+u}e^{-\kappa u}\dd u
 \ge\frac{1}{\sqrt{\pi\kappa}}-1>8/7 .
\]
Thus $\kappa>1/16$.

Let $R(z)=\prod_{i\ge3}(z-z_i)$. The product of the center sign with $R$ changes sign only at $z_1,z_2$, so $(z_1,z_2)$ contains half the mass of $\abs R e^{-z}$. For degree at most $m-2$,
\begin{equation}\label{eq:lag}
 \norm{R e^{-z}}_\infty\le2(m-1)\norm{R e^{-z}}_1\quad(z\ge0).
\end{equation}
Indeed the functions $\sqrt2e^{-z}\mathsf L_j(2z)$, with $\mathsf L_j(x)=e^x(\mathrm{d}/\mathrm{d}x)^j(x^j e^{-x})/j!$ the ordinary Laguerre polynomials, are orthonormal by integration by parts. For standard normal $G$,
\[
 e^{-z}\mathsf L_j(2z)=\frac1{j!}\E[\He_j(G)^2 e^{\ii\sqrt{2z}G}].
\]
This follows by multiplying two Hermite generating functions and taking equal degrees. Hence the left side has modulus at most one. Each expansion coefficient of $R e^{-z}$ is bounded by $\sqrt2\norm{R e^{-z}}_1$, proving \eqref{eq:lag}. Consequently $z_2-z_1\ge1/(4(m-1))$. Using $\kappa\le z_1(1+(m-1)/z_2)$, $z_2<1$ gives $z_1>1/(64m^2)$.

Let $w_*=b/a$ and $C_*=2/\sqrt\pi$. Equations \eqref{eq:z1} and \eqref{eq:twomeans} with $c<1$ give
\[
 1+1/w_*+(1+1/w_*)a\le1+z_1/\alpha<2(1-1/w_*^2).
\]
Thus $w_*>2/(1-a)\ge2+2a=w_0$. For odd $m$, $E=v_1\ge C_*a(1-a^2)>1.5a^2$ and $r>0$. For even $m$, $E=v_2-2v_1$ and
\[
 E\ge C_*a^2(2-a w_0^3/3)>1.49 C_*a^2>1.5a^2
\]
by $\erf(b)\ge\erf(a w_0)$ and the linear lower bound for the exponential.

For even $m$, $r=(u_2-2u_1)/E$ with speed \eqref{eq:speed}. If $w_*\ge3$, then
\[
 u_2\ge C_*a w_*(1-z_2),\quad
 2u_1\le C_* a(1+w_*),\quad E\ge C_*a((1-z_2/3)w_*-2).
\]
Here we used $\beta<ab$ and $\alpha>z_1$. Since $z_2<0.2$, these bounds give $r\ge-2$. For $w_0\le w_*\le3$, $\beta<0.06$ and $h_0$ has Lipschitz constant $2/3$. The covariance representation of $\beta-\alpha$ and \eqref{eq:twomeans} imply
\[
 \beta-\alpha\le\frac{2\E_\omega t^2}{3-2\beta}\le0.71 a^3w_*(w_*+1).
\]
Indeed $\E_\omega h_0\ge1-2\beta/3$ and the covariance in absolute value is at most $(2/3)\operatorname{Var}_\omega(t)$ by pairing two independent copies. Hence
\[
 (2u_1-u_2)/(C_*a)\le0.71 a w_*(w_*+1)+w_*^3 a^2-w_*+2 .
\]
This is convex in $w_*$. At $w_0,3$ its values divided by $a$ are at most $4.732,4.338$ respectively by $a\le0.13$. We conclude, with the same speed normalization,
\begin{equation}\label{eq:early}
 E>1.5z_1,\qquad r\ge-3.5 .
\end{equation}

\subsection{The last two cuts}
Now write $b=z_{m-1}>6.5$, $c=z_m=b+d$ and $P_1(z)=\prod_{i\le m-2}(z-z_i)$. Equation \eqref{eq:bary} yields
\[
 B_1=P_1(c)/P_1(b)=e^d(1+\alpha/c)/(1+\alpha/b),\qquad
 0.99e^d<B_1<e^d.
\]
Since $\log B_1=\sum_{i\le m-2}\log(1+d/(b-z_i))\ge(m-2)d/c$, we have $m<c+2$. The center sign times $P_1$ changes sign only at $b,c$. Orthogonality gives more mass of $\abs{P_1}e^{-z}$ on $(b,c)$ than on $(c,\infty)$. Expand $P_1(b+x)/P_1(b)=1+\sum_{j=1}^{m-2}a_j x^j$ with $a_j>0$. This increasing tilt of the exponential gives $d>\log 2$. Integrating each term gives
\[
 e^d-2>\sum_{j=1}^{m-2}a_j j!\left(2\sum_{i=0}^j d^i/i!-e^d\right).
\]
For $d\le1.3$ we have $2+2d-e^d>0$ and $j!\ge d^{j-1}$. The right side is at least $(2+2d-e^d)(B_1-1)/d$. Therefore
\[
 (e^d-2)/(0.99e^d-1)>(2+2d-e^d)/d .
\]
The left side increases and the right side decreases. At $1.3$ they are respectively below $0.64$ and above $0.71$. Thus $d>1.3$.

\begin{proof}[Completion of Lemma~\ref{lem:tangent}]
Formula \eqref{eq:Htail} shows that $\mathcal H$ decreases, $\sqrt z\mathcal H(z)$ increases and $\mathcal H(z)<1/\sqrt{\pi z}$. Using \eqref{eq:speed},
\[
 \lambda_{m-1}>2b,\qquad 1<\lambda_m/\lambda_{m-1}\le c/b,\qquad
 \rho=Z/Y<e^{-d}.
\]
For the strict lower ratio use the increasing factors $(z+\beta)/\sqrt z$, $z/(z+\alpha)$ and $1/\mathcal H(z)$ for $z>\beta$. For the upper ratio use that $(z+\beta)/(z+\alpha)$ decreases. By \eqref{eq:early}, $\lambda_{m-1}+r>0$ and
\[
 1<D_*\le 1+d/(b-1.75)\le1+d/4.5 .
\]
Consequently $H>0$, $0<l=\rho D_*<0.36$ and $\rho D_*^2<0.46$, using decreasing upper bounds for $d\ge1.3$. Also $Z<e^{-c}/\sqrt{\pi c}$, $E>1.5/(64m^2)$ and $m<c+2$. Hence
\[
 \frac{Z}{E}(D_*-1)^2
 \le\frac{64(c+2)^2e^{-c}(c-6.5)^2}{1.5\cdot4.5^2\sqrt{6.5\pi}}<0.05.
\]
For the last inequality put $x=c-6.5$, use $(c+2)^2\le8.5^2e^{4x/17}$ and maximize $x^2 e^{-13x/17}$ at $34/13$. Equation \eqref{eq:L2} now gives $L_2/Z>1-2(0.36)+2(0.36)^2-0.46-0.05>1/40$.
\end{proof}

\begin{proof}[Completion of Lemma~\ref{lem:entry}]
Here $0<\alpha<\beta<0.037$ by \eqref{eq:anchor} and \eqref{eq:twomeans}. Thus
\[
 w_{m-1}/w_m\ge e^d/\sqrt{1+d/b}>3,\qquad
 \rho=Z/Y<e^{-d}<0.273 .
\]
In particular $Y>3Z$ and $B$ has the claimed sign in each parity. Put
\[
 a_i=e^{-z_i}\frac{\sqrt{z_i}}{z_i+\alpha}
       =\frac{B_* b_i}{\alpha\sqrt{z_i}},\qquad
 a_{\rm sum}=\abs{\sum_i e_i a_i}
   =\frac{B_*}{\pi\alpha}\int_0^\infty\frac{\dd t}{\sqrt t P_+(t)}.
\]
The partial fractions give the odd zero rows and the sign $e_1$ of the balance row, so $u_i^+=a_i/a_{\rm sum}$. By \eqref{eq:z1}, $\prod_{i>1}(1-z_1/z_i)>1/2$, whence $\sum_{i>1} z_1/z_i<0.7$. Put $t=z_1 x$ in the integral and use $1+s\le e^s$ and $v_1\le2\sqrt{z_1/\pi}$. Then
\[
 a_{\rm sum}/v_1\ge\frac{\sqrt\pi}{4\alpha}\mathcal H(0.7)>5.70,\qquad
 \mathcal H(z)=\frac1\pi\int_0^\infty\frac{e^{-zx}}{\sqrt x(1+x)}\dd x .
\]
The integral identity follows by a Laplace integral in \eqref{eq:Htail}. The numerical lower bound uses $\alpha<0.037$ and the enclosure of $\mathcal H(0.7)$ in \texttt{entry.py}. Formula \eqref{eq:Htail} and Jensen's inequality give
$1/\sqrt{\pi(z+1)}\le\mathcal H(z)\le1/\sqrt{\pi z}$. For $i=m-1,m$ it follows that $1.76<a_i/(1-v_i)<1.905$. Therefore
\[
 \frac{a_{m-1}-2a_m}{Y-3Z}
 \le\frac{1.905-3.52\rho}{1-3\rho}<5.22 .
\]
The last inequality gives $U<0$ for odd $m$, and $a_m/Z<5.70$ gives $U>0$ for even $m$. This proves $UB<0$ and the perturbation argument above completes the proof.
\end{proof}

\section{The minimum count with one matched moment}\label{app:first}
It remains to construct an admissible family for $M=1$ and $n\ge1$. We have $m=n+2$ cuts and $N=m+1=K$ intervals with signs $s_i=e_i$ from Appendix~\ref{app:centers}. We use $L_j=\sum_i s_i\rho_i C_i^j$ for these intervals. Only $L_1$ is a matched signed moment in this appendix.

\subsection{Two simple intersections with a common moment plane}
\begin{lemma}\label{lem:chord}
There exist rational $0<C_1<\cdots<C_N$ such that the curve preserving balance and $I_0=\cdots=I_{n-1}=0$ has two simple intersections with $L_1=0$ near the orthogonal center. The values of $I_n$ have opposite signs there. On neighborhoods of the intersections $L_j>0$ for all $j\ge2$ if $m\ge4$, and for all $j\ge3$ if $m=3$. The ratios $L_{j+1}/L_j$ are uniformly bounded over those ranges.
\end{lemma}
\begin{proof}
Start with the tangent choice of Lemma~\ref{lem:tangent}. For $x>0$, $L_x$ is a combination of at most three exponentials with distinct positive bases $H,H+l,H+1-l$ and positive coefficient at the largest base. An exponential sum of this form has at most two zeros counting multiplicities, by division by the first exponential and Rolle induction. There is a zero at one. Positivity at two, or at three if $m=3$, persists thereafter. A later nonpositive value would force at least two more zeros, since the sum is eventually positive. For integer powers the positivity persists uniformly under small perturbations. The separated final base dominates uniformly at large degrees, and only finitely many earlier ones require continuity. The same argument bounds the ratios.

Write the curve as $V(a)$, with $v_1(a)=v_1(0)+a$. We claim that $T(a)$ cannot remain in the span of $T(0),\dot T(0)$ locally. Otherwise $-2\sum_{i=1}^m s_i T_i=1$ and $s_i\rho_i=T_{i-1}-T_i$ force $V(a)$ to be affine. Its cuts would move at constant positive speeds. By analytic continuation along this line, the retained $m-1$ equations would hold up to the first collision or arrival at one. The integrals are continuous there by integrability. An internal collision removes at least two changes, as does simultaneous arrival of two cuts at one. Both contradict the determinant test for $m-1$ equations. Thus only the last cut could arrive alone. In the identity $\dot I_0=2\sum s_i\dot v_i\zeta(v_i)=0$ its term alone would diverge.

The nonzero determinant following \eqref{eq:gaps} allows all other gaps to be made small and strictly positive while keeping $L_1=\dot L_1=0$. Allowing a common positive rescaling of all gaps removes the normalization $g_m+2g_{m-1}=1$ and gives a relatively open subset of the common nullspace. By the preceding claim one can choose $g$ there so that $\varphi(a)=T(a)\cdot g$ is not identically zero. Write $\varphi(a)=c a^p+O(a^{p+1})$, $p\ge2$, $c\ne0$.

For a small fixed $r>0$ impose $T(\pm r)\cdot(g+\Delta g)=0$, varying only the $H,l$ directions of \eqref{eq:gaps}. The average and centered difference of the equations have coefficient matrix tending to the same invertible matrix, so $\Delta g=O(r^{p-1})$. The derivative of the correction at either endpoint differs from its secant slope by $O(r\norm{\Delta g})$. The corrected derivatives are
\[
 c r^{p-1}\left(p(\pm1)^{p-1}-\ind{p\ \mathrm{odd}}\right)+O(r^p).
\]
Both are nonzero. The signs of $I_n$ are opposite by Lemma~\ref{lem:center}. Move $C_1$ to a small positive value by translation and approximate all ratios by rationals. The two simple intersections and the strict high-moment properties persist.
\end{proof}

\subsection{Two small-signal scalings}
Let $h>0$ be small, and write $a_i$ for radii before a common scale factor. Retain balance and impose
\[
 \begin{array}{c|ccc}
 & a_i & L_1 & d_0\\ \hline
 n=1 &h C_i & h^2 &3\\
 n\ge2&1+h C_i & h &2
 \end{array}
\]
At either simple intersection eliminate two cut variables using balance and the $L_1$ condition, leaving $n$ analytic local coordinates. Write $\mathcal M_j=\sum_i p_i s_i a_i^j$. In both cases $\mathcal M_1=h^{d_0}$. For $n=1$, $\mathcal M_j=h^j L_j>0$ at odd $j\ge3$, and $\mathcal M_{j+2}/\mathcal M_j$ is uniformly bounded also at $j=1$. For $n\ge2$,
\[
 \mathcal M_j=j h^2+\sum_{i=2}^j \binom ji h^i L_i>0\qquad (j\ge2).
\]
In $\mathcal M_{j+1}-\mathcal M_j=h\sum_{i=0}^j\binom jih^i L_{i+1}$, the first two terms are bounded by $\mathcal M_j/j$ and $2\mathcal M_j/(j-1)$ for $j\ge2$. The remainder is at most $Ch\mathcal M_j$ by Lemma~\ref{lem:chord}. Since $\mathcal M_2=(2+L_2)h^2$, the ratio of consecutive positive moments is uniformly bounded.

Thus for either scaling the tilted odd moments obey
\[
 \left|\sum_i p_i s_i a_i^j e^{-\tau^2 a_i^2/2}-\mathcal M_j\right|
 \le \mathcal M_j(e^{C\tau^2/2}-1)<\mathcal M_j/2
\]
for a common sufficiently small signal window $0\le\tau\le\tau_0$. This proves the sign on the whole positive observation axis by expansion of $\sinh$. The first term bounds the numerator below by $\frac12 h^{d_0}\tau y$ there. Summing the upper bounds with $\mathcal M_{2j+1}\le C^j h^{d_0}$ gives $C h^{d_0}\tau\abs y e^{C\tau\abs y}$. As before these yield the two scalar scales.

\subsection{Leading terms and analytic division}
Set $x=\tau^2$ and $f_h(x)=A_1/(h^{d_0}\tau)$ in these local coordinates. In \eqref{eq:primitive} all cuts are interior. The folded law is even in $\tau$ and its inverse at each cut is analytic near the chosen parameters. Every signed primitive is odd in $\tau$ and divisible analytically by $h^{d_0}$. For $n=1$ this follows by expanding at zero radius, using $\mathcal M_1=h^3$. For $n\ge2$ expand at radius one. Balance kills the constant and $hL_1=h^2$. Thus $f_h$ extends analytically at $h=x=0$. Since each lower-order primitive vanishes identically, moving quantiles do not contribute additional terms at the first surviving order.

In the limit $f_0=\int_0^1 S(u)K(x,\zeta(u))\dd u$. For $n=1$ the expansion gives
\[
 K(x,q)=q+x(L_3/6)(q^3-3q).
\]
For $n\ge2$ let $\Phi(Y-\tau)+\Phi(Y+\tau)-1=d(q)$. Thus $\partial_\tau Y=\tanh(\tau Y)$, $Y(0,q)=q$. With $b(a)=e^{-\tau^2a^2/2}\sinh(\tau a y)$ the leading signed term is $b'(1)+(L_2/2)b''(1)$. Divide by $\tau$ and the limiting relative density at $y=Y$. This gives
\[
 K=Y-\tau\tanh(\tau Y)+
       \frac{L_2}{2}\tau\{(Y^2+\tau^2-1)\tanh(\tau Y)-2\tau Y\}.
\]
Write $\tanh z=\sum_{j\ge1}b_j z^{2j-1}$. Since $b_1=1$ and
$(2j-1)b_j=-\sum_{r=1}^{j-1}b_rb_{j-r}$ for $j\ge2$, $\sgn b_j=(-1)^{j-1}$. The differential equation shows inductively that $[\tau^{2j}]Y$ is an odd polynomial of degree at most $2j-1$ for $j\ge1$. Replacing any zero-order $Y$ factor by a higher-order correction loses at least two degrees for the same power of $\tau$. Only $\tau Y^2\tanh(\tau Y)$ contributes to $q^{2j+1}$ in $[x^j]K$, with coefficient $L_2 b_j/2$ after multiplication. The coefficients can be integrated termwise through every fixed order because $\abs{Y-q}\le\abs\tau$ and the differentiated equation has polynomial envelopes in $q$.

In both cases $[x^j]f_0=\sum_{i\le j}c_{ji} I_i$ through $j=n$, with nonzero diagonal of the same sign at both intersections for each fixed $j$. The first $n$ integrals have invertible derivative in the remaining coordinates. Indeed the only tangent preserving those rows and balance is cut transversely by the simple moment intersection. The same holds for the first $n$ coefficients of $f_0$. Its coefficient at $n$ has opposite nonzero signs on the two branches.

Divide $f_h$ analytically by a monic polynomial near $x^n$ on a small circle around zero, using the contour formulas of Section~\ref{sec:multi}. At $x^n$ the remainder consists of the first $n$ coefficients. The implicit function theorem makes the remainder zero analytically in $h$ and the polynomial coefficients. On a smaller neighborhood and signal window, the quotient retains its strict sign and two-sided bounds. Fix a small rational $c>0$ and use actual first-axis radii $s c a_i$. The effective signal is $\tau=c s t$. Use scaled nodes $(cs)^2 x_i$ so that all targets lie in this neighborhood. After pulling back the quotient the multiplier in \eqref{eq:factor} is $(h^{d_0}/\eta)(cs)^{2n+1}G(t)$, uniformly bounded above and below.

To see the last bound and implement the integer model, take $\Lambda$ clearing the denominators of $c,c C_i$. Choose
\[
 N_0=\left\lfloor(D/(L_0\Lambda))^{1/(3d_0)}\right\rfloor,\qquad
 h=N_0^{-1},\quad Q_0=\Lambda N_0^{3d_0},\quad s=L_0 Q_0/D .
\]
Then $Q_0 X_0$ is integral with first coordinate $\pm c a_i$ in $X_0$, $s\to1$ and $h^{d_0}\asymp\eta$. Take $c$ sufficiently small also to keep $\abs{c a_i}\le1$. Apply Appendix~\ref{app:integer} and use extra amplitudes $s$. This completes the existence proof in Theorem~\ref{thm:min}.

\section{One family for nodes tending to zero}\label{app:edge}
\begin{proposition}\label{prop:edge}
For $M\ge2$, $n\ge1$ there is one fixed admissible family at $K=M+n+2$ such that every target satisfies
\begin{equation}\label{eq:edgerate}
 1-\inf_{0<t\le T}\min_{\pi\in\{p,q\}}\Dscr_\pi(p,q;t)
 \le C\left(\eta(\log(1/\eta))^{n-1/2}+\sum_{i=1}^n x_i\right).
\end{equation}
The quotient lower bound in this family is a fixed positive number. This is an attainable estimate. Its optimality is open here.
\end{proposition}
In particular all nodes may coincide at zero while the disagreement tends to one. The fixed gap of Theorem~\ref{thm:gap} applies to distinct interior nodes held away from this limit.

\subsection{The drift of the limiting equations}
Use the notation of Lemma~\ref{lem:entry}, $m=n+1$ and $N=n+3$. Choose a small rational $c>0$ and use $\tau=cs t$, $x=\tau^2$, scaled nodes $\lambda_i=(cs)^2x_i$, their sum $\Lambda=\sum_i\lambda_i$ and $P_\lambda(x)=\prod_i(x-\lambda_i)$. We take $c$ small enough for the conditions below. The limiting kernel and function are
\[
 K(x,y)=\frac{\sinh(\sqrt x\,y)}{\sqrt x},\qquad
 f_0(x,V')=\int_0^1 S_{V'}(u)K(x,\zeta(u))\dd u ,
\]
with $V'$ a complete core cut list. Divide $f_0$ by $P_\lambda$ as in Section~\ref{sec:multi}. Solve balance and the $n$ remainder equations for the $m$ interior cuts. At the two faces $(0,V),(V,1)$ with $\Lambda=0$ their Jacobians are $2J,-2J$. When the end interval remains empty the two interior lists agree for every small $\Lambda$, since the steps are opposite. Using $P_\lambda(x)=x^n-\Lambda x^{n-1}+O(\Lambda^2)$ in coefficients gives
\begin{equation}\label{eq:drift}
 V(\lambda)=V+c_1\Lambda w+O(\Lambda^2),\qquad
 c_1=\frac{I_n(S_m)}{2(2n+1)!}>0 .
\end{equation}
Indeed the linear remainder change at the positive face is confined to the highest row and equals $2c_1\Lambda$. The quotients at the two faces at zero are $\pm2c_1$, with strict signs throughout a small common neighborhood.

Allow a first interval of length $a$ at the positive face and a last interval of length $d$ at the negative face. The end integrals are continuous at zero, and the interior Jacobian remains uniformly invertible. Denote the resulting lists by $(a,V^+)$ and $(V^-,1-d)$. Let $K_j(y)$ be the divided difference of $K(\cdot,y)$ at $\lambda_1,\ldots,\lambda_j$, including repeated nodes. As the corresponding length and $\Lambda$ tend jointly to zero,
\begin{equation}\label{eq:edgeder}
 \partial_a V^+\to u^+,\qquad
 \partial_d V^-/K_n(\zeta(1-d))\to-w .
\end{equation}
The first assertion uses the finite left endpoint. For the second, replace the remainder rows by the Newton divided differences. The monomial formula from Section~\ref{sec:multi} makes each $K_j$ positive at $y>0$ and increasing weakly in each nonnegative node. For $j\ge2$,
\[
 \frac{K_{j-1}(y)}{K_j(y)}\le
 \frac{(2j-1)(2j-2)}{y^2}+(j-1)\max_i\lambda_i.
\]
Replace the numerator nodes one at a time by zero. Each change is the replaced node times the next divided difference with an inserted zero, bounded by that node times $K_j$. The all-zero powers give the first term. Also $K_1(y)\ge y$. Thus the column $(1,K_1,\ldots,K_n)^\top/K_n$ tends to $\mathbf e_m$ at the right end as $\Lambda\to0$. Implicit differentiation for $d>0$ proves \eqref{eq:edgeder}.

\subsection{A common moment and the rounding error}
Let $U,B,C$ be the directional derivatives from Lemma~\ref{lem:entry}. Denote the common limiting moment by $d_*$. Perturb only the last gap by $\eps(B-C)/Z$ and prescribe the common value $d_\eps=d_*-\eps C$. Write $h=Q^{-1/3}$, $R=\log(1/h)$ with $Q$ as in Appendix~\ref{app:integer} and a fixed denominator $L_d$ clearing $c$ and the scaled exterior radii below. Set
\[
 \eps=A h R^{n-1/2},\qquad
 L_e=\left\lfloor\frac1{h R^{1/4}}\right\rfloor .
\]
Round each perturbed ratio to the nearest point of $L_e^{-1}\mathbb Z$, obtaining $C_i^\eps$ with errors $O(hR^{1/4})=o(\eps)$. Let $\mathcal L_\eps$ use these ratios. The positive face has last mass $Z$, the negative face zero. By \eqref{eq:drift}, the moment residuals $G_\pm=\mathcal L_\eps-d_\eps$ at zero end length are
\begin{equation}\label{eq:round}
 G_\pm(0,\lambda)=(\eps+c_1\Lambda)B_\pm+
 O((\eps+\Lambda)^2)+O(hR^{1/4}),\qquad (B_+,B_-)=(B,C).
\end{equation}
The final term is the first-order error of changing the rounding grid. It need not be of quadratic order. By \eqref{eq:edgeder} the two length derivatives tend to $U$ and, after division by $K_n$, to $-C$. Their signs oppose their respective leading residuals. On a sufficiently small fixed length interval the derivative magnitudes are bounded below and control the norms of the corresponding full cut velocities. At the right end this uses $K_n\to\infty$ and its integrability as a function of the length.

\subsection{Restoring the finite equations near the boundary}
Use core radii $r_i=h^3L_e C_i^\eps$ before multiplication by $cs$, with $M-1$ fixed distinct positive rational exterior radii in $(1/2,1]$ ending at one. Denote all unscaled radii by $r_i$ in this appendix. The last baseline mass is $h$ and the others are $h^2$. Deduct them from the last core interval. Equations \eqref{eq:external}--\eqref{eq:remaining} apply with $\ell_0=h^3L_e$ and one remaining moment row $d_\eps$. The exterior corrections and their first cut derivatives are $O(h^2R^{-1/4})$, smaller than the baseline masses. The remaining row differs from $\mathcal L_\eps$ by $O(h)$ in value and first derivatives because of the exterior deduction. The grid is integral since $h^3=1/Q$ and $L_e C_i^\eps$ are integers. Restrict the varying end length to $[4h,\theta_0]$ with small fixed $\theta_0$. Every core mass stays positive, including the donor, and every retained cut $V_i'$ lies in $[4h,1-4h]$.

We record the derivative estimates needed as the last quantile diverges. Use $F$ and the primitive $H$ of \eqref{eq:fold} and \eqref{eq:primitive} with effective signal $\tau$. Write
\[
 B_h(x,y)=e^{x/2}H(y)/(h\tau),\qquad
 B_0(x,y)=\int_0^y d'(z)K(x,z)\dd z .
\]
Let $E(y)$ denote a bound of the form $C_2 e^{C_2 y}$ with $C_2$ allowed to increase. Uniformly on the small real window,
\begin{align*}
 F-d&=O(h\phi E),& F_y&\ge c_2\phi,\\
 B_h-B_0&=O(h),& \partial_y(B_h-B_0)&=O(h\phi E).
\end{align*}
The error bounds include up to $n$ derivatives in $x$ and one in any cut variable. Those containing $\phi$ allow any fixed finite number of $y$ derivatives. Indeed the paired folded shift minus $d$ is $O(r_i^2\phi E)$ by Taylor expansion. For the primitive use
\[
 \frac{\partial_y B_h}{d'(y)}
  =\sum_i\frac{p_i s_i r_i}{h}e^{(1-r_i^2)x/2} K(r_i^2 x,y).
\]
The final coefficient is $1+O(h)$, the other coefficients and all coefficient derivatives are $O(h)$. Bounds on fixed complex $x$ disks and integration in $y$ give the assertions.

Let $z=\zeta(V_i')$ and $y=F^{-1}(V_i')$. Bounded translations imply $\abs{y-z}\le C_2$, so $y=O(\sqrt R)$. The mean value theorem and repeated implicit differentiation give
\[
 \abs{y-z}+\sum_{j=1}^n\abs{\partial_x^j y}\le h E(y).
\]
Each highest derivative is divided by $F_y$, and the remaining products contain a density and a factor $h$. Thus $B_h(x,y)-B_0(x,z)$ and its total $x$ derivatives through order $n$ are $O(h)$, since the motion terms also contain $\phi E$. For a cut derivative keep the exact identity
\[
 D_{V_j'}[B_h(x,y)]
 =\partial_{V_j'}B_h+\frac{\partial_y B_h}{F_y}
       \big(\ind{i=j}-\partial_{V_j'}F\big).
\]
The density cancels in the ratio, whose difference from $K(x,y)$ is $O(h E(y))$ with the needed fixed partial derivatives. Thus the total cut derivative differs from $\ind{i=j}K(x,z)$ by $O(h e^{C_2\sqrt R})=o(1)$ also through $n$ total $x$ derivatives.

Consequently $f_h=e^{x/2}A_1/(h\tau)$ differs from $f_0$ in $C^n_x$ by $O(h)$ and after a cut derivative by $O(h e^{C_2\sqrt R})$. The same estimates hold after real divided differences and hence for the remainder and quotient, including multiple nodes. The uniformly invertible interior matrix gives actual interior cuts within $O(h)$ of the limiting ones. Their derivatives in the end length differ by $O(h e^{C_2\sqrt R})$ by the implicit equations, since the limiting end column is bounded by $C_2e^{C_2\sqrt R}$. Thus the actual moment residual retains both the strict derivative sign and the control of cut velocity on $[4h,\theta_0]$. At a fixed length the additional error in \eqref{eq:round} from restoring the true equations is $O(h)$.

\subsection{The missing tail interval}
It remains to compare the limiting residual at length zero with its value at $4h$. On the left this costs $O(h)$. On the right the power series gives $K_j(y)\le C_2(1+y)^{2j-1}e^{\sqrt\Lambda y}$, for instance by the integral representation of a divided difference and the derivative bound on the kernel series. Thus the cost is at most
\[
 C_2\int_0^{4h}(1+\zeta(1-u))^{2n-1} e^{\sqrt\Lambda\,\zeta(1-u)}\dd u
 \le C_3 hR^{n-1/2}e^{C_3\sqrt{\Lambda R}}.
\]
Substitute $u=4h e^{-v}$ and use $\zeta(1-u)\le\sqrt{2\log(2/u)}$. The remaining polynomial times $e^{C_3\sqrt v-v}$ is integrable. When $\Lambda R\le1$, choose fixed $A$ large enough to make this cost smaller than a quarter of the leading term in \eqref{eq:round}. When $\Lambda R>1$, division by $\Lambda$ gives the uniform bound $C_3 hR^{n+1/2}e^{C_3\sqrt{\Lambda_0 R}}\to0$ for $\Lambda\le\Lambda_0$.

At length $4h$ the original residual sign therefore persists. At a fixed small $\theta_0$ the sign is opposite after shrinking the scaled node window. Monotonicity gives a unique interior zero. Integrating the velocity bound gives displacement from the original face at most $C_4(\eps+\Lambda)$, including the length itself. For each finite batch the actual equations are analytic near their real solutions, and the coefficient division and local uniqueness argument gives analytic weights on a neighborhood of the target set. The quotient retains its uniform nonzero bounds by the preceding convergence. Its multiplier in \eqref{eq:factor} is
$(h/\eta)(cs)^{2n+1}G(t)e^{-\tau^2/2}$, bounded above and below by positive constants.

The last exterior mass dominates all negative tilted odd coefficients since the maximum core radius is $O(h^2R^{-1/4})$. The numerator bounds and the two scales follow as in Appendix~\ref{app:integer}. Both folded CDFs are $d+O(h)$ uniformly. Transporting the cuts of the nearly complementary lists under either law costs $O(h)$ in addition to their displacement. Since $h\asymp\eta$ and $\Lambda\le C_4\sum x_i$, this proves \eqref{eq:edgerate}.

\section{Arithmetic certificates}\label{app:arithmetic}
\subsection{The orthogonal systems}
The verification uses exact rational arithmetic and integer intervals rounded outwards on a mesh $10^{-110}$. The identity $\pi=16\arctan(1/5)-4\arctan(1/239)$ with consecutive alternating sums gives $\pi$. For $z=y^2/2<11$ evaluate $e^{-z}$ and $d(y)$ by enclosing the sums
\[
 \sum_{j\ge0}\frac{(-z)^j}{j!},\qquad
 \sqrt{2/\pi}\, y\sum_{j\ge0}\frac{(-z)^j}{j!(2j+1)}
\]
between the partial sums through degrees $200$ and $201$ in $z$. The terms decrease in magnitude beyond the cutoff. Square roots use integer floor and ceiling bounds. A floating-point quantile proposal is used only to find a candidate interval. Both endpoints are tested by strict inequalities.

For example, applying these tests to $C(v)$ of Section~\ref{sec:lower} brackets its unique zero by
\[
 0.31011187581258072362<u<0.31011187581258072363 .
\]
The expression in \eqref{eq:velocity} is then between $0.098845640966940929$ and $0.098845640966940930$, with the displayed endpoints rounded outwards.

For the higher centers let $G(y)$ be the balance and moment rows in \eqref{eq:checkrows}. For a rational trial vector $y^*$ let $B$ be the matrix of interval midpoints of the inverse Jacobian at the trial vector. On $W=y^*+[-r,r]^m$ enclose
\[
 q=\sup_{y\in W}\norm{I-BG'(y)}_\infty,\qquad b=\norm{BG(y^*)}_\infty .
\]
The conditions $q<1$, $b+qr<r$ certify a zero by contraction of $y-BG(y)$. Nonsingularity of $B$ follows from $q<1$. The tangent check uses cumulative moment rows, namely $e_1/2-\sum_i e_i e^{-z_i}\sum_{h=0}^j z_i^h/h!$ for $0\le j\le m-2$. The entry check uses the separate powers of \eqref{eq:checkrows}. The two equivalent systems give the following strict interval bounds.
\begin{center}
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
Program & Systems & Radius $r$ & $q$ below & $b$ below\\
\midrule
\texttt{central.py} & $3\le m\le8$ & $10^{-29}$ & $10^{-11}$ & $10^{-36}$\\
\texttt{entry.py} & $2\le m\le8$ & $10^{-28}$ & $10^{-12}$ & $10^{-38}$\\
\bottomrule
\end{tabular}
\end{center}
Interval elimination on these boxes verifies the tangent signs in Lemma~\ref{lem:tangent} with $u_1=1$. For $m=3$ it gives $L_3>0.0006$ and $L_2<0$. For $4\le m\le8$ it gives $L_2/Z>0.18$. The entry calculation gives $Y>3Z$, $(-1)^m U>0$ and $(-1)^m B<0$ throughout its tested range. Here $B$ denotes the derivative of Lemma~\ref{lem:entry}. The program omits the factorials from the odd rows, so its $w$ is multiplied by $(2n-1)!$ to recover the vector used in the text. This positive rescaling preserves both derivative signs. At $m=8$ the enclosed values of $z_1,z_2,z_3,z_7$ lie in
\[
 (0.01625,0.01626),\ (0.18981,0.18982),\
 (0.66605,0.66606),\ (6.57700,6.57701).
\]
The analytic estimates in Appendix~\ref{app:centers} extend beyond these finite systems. The programs \texttt{bounds.py} and \texttt{entry.py} verify the rounded constants used there.

\subsection{What the batch checks certify}
The main calculations require only Python's standard library. The data module solves for the exact rational direction by elimination. The source checker reconstructs each integer array and verifies the raw pixels and the threshold topology. The derivative checker encloses the whole $x$ interval on the parameter cells of Section~\ref{sec:finite}. The direct integration checker uses Gaussian CDF differences at individual sources. The program \texttt{visuals.py} checks every threshold mask and compares the plotted cuts, sign intervals and rounded rates with the computed enclosures. The common-target checker \texttt{frontier.py} verifies all four derivative boxes, endpoint order tests and the two inequalities \eqref{eq:cert}. Strict bracketing in the folded law certifies every inverse used at the unit signal. For an interval of parameters, the sign of $F_{p,t}(y)-P_i$ at a fixed $y$ is controlled by its two parameter endpoints because it is affine.

A second calculation constructs the direction from barycentric weights and evaluates Gaussian probabilities and derivatives with Arb balls. The derivative calculation expands the implicit cut equations in real $t$, with the order-twelve remainder bounded on covering intervals. The separate root calculation bisects the branch intervals and integrates the ordered physical cuts under each law. Symbolic checks cover the cubic identities, score expansion and interpolation examples. The finite checks are deterministic bounds and algebraic identities. They use no simulated samples.

\head{Zero-signal convention}
If a normalized kernel $B(x,\theta)$ has $B(0,\theta)=I_0(\theta)$, then $\partial_\theta B(0,\theta)=I_0'(\theta)$ by analytic extension. For example, a bound $\abs{\partial_\theta B-I_0'}<500x$ valid at positive $x$ gives equality of the two sides at zero, and the closed-interval estimate uses $\le500x$. The constant in this example belongs to a separate small-window calculation identified in \texttt{PROVENANCE.md}, Incorporated corrections, item~2. The present two batches use Table~\ref{tab:derivative} directly. In every case the infimum defining $d_b$ is over strictly positive signals.

\clearpage
\phantomsection
\pdfbookmark[1]{References}{refs}
\end{document}